\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.9in,bottom=0.95in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{184D63}
\definecolor{pluscol}{HTML}{184D63}
\definecolor{minuscol}{HTML}{B4552D}
\usepackage{tikz}
\usetikzlibrary{calc,arrows.meta}
\usepackage{booktabs,array}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={The polarization exponent on the critical Ashkin-Teller line},pdfauthor={Yan Ru Pei},pdfkeywords={Ashkin-Teller model, six-vertex model, polarization, critical exponent, height function, Gaussian free field, random-cluster representation, one-arm exponent}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\mathrm d}
\newcommand{\one}{\mathbf 1}
\newcommand{\EE}{\mathbf E}
\newcommand{\QQ}{\mathbf Q}
\newcommand{\Wi}{\mathbb W}
\newcommand{\Le}{\mathbb L_\circ}
\newcommand{\Lo}{\mathbb L_\bullet}
\newcommand{\Ve}{V_\circ}
\newcommand{\Vo}{V_\bullet}
\newcommand{\Ee}{E_\circ}
\newcommand{\Eo}{E_\bullet}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}
\newcommand{\cF}{\mathcal F}
\newcommand{\Agr}{\mathrm{Agr}}
\newcommand{\CR}{\operatorname{CR}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Alt}{\mathrm{Alt}}
\newcommand{\Geo}{\mathrm{Geo}}
\newcommand{\xP}{x_P}
\newcommand{\joined}[1]{\xleftrightarrow{\,#1\,}}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\numberwithin{equation}{section}
\makeatletter
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}{4pt plus 2pt minus 1pt}{-0.8em}{\normalfont\normalsize\bfseries}}
\renewcommand{\section}{\@startsection{section}{1}{\z@}{-11pt plus -3pt minus -2pt}{5pt plus 1pt}{\normalfont\Large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}{-8pt plus -2pt minus -2pt}{3pt plus 1pt}{\normalfont\large\bfseries}}
\def\thm@space@setup{\thm@preskip=5pt plus 2pt minus 1pt\thm@postskip=\thm@preskip}
\renewenvironment{proof}[1][\proofname]{\par\pushQED{\qed}\normalfont\topsep3pt plus 2pt\relax\trivlist\item[\hskip\labelsep\itshape#1\@addpunct{.}]\ignorespaces}{\popQED\endtrivlist\@endpefalse}
\makeatother
\newtheorem{main}{Theorem}
\newtheorem*{gff}{Theorem G}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\AtBeginDocument{\setlength{\abovedisplayskip}{5pt plus 2pt minus 2pt}\setlength{\belowdisplayskip}{5pt plus 2pt minus 2pt}\setlength{\abovedisplayshortskip}{2pt plus 2pt}\setlength{\belowdisplayshortskip}{4pt plus 2pt minus 1pt}}
\title{\bfseries The polarization exponent\\on the critical Ashkin-Teller line}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 2026}
\begin{document}
\maketitle

\begin{abstract}
In the Ashkin-Teller model two Ising models \(\tau,\tau'\) with the coupling \(J\) interact through a four-spin coupling \(U\). We consider the square lattice and the self-dual line \(\sinh2J=\ee^{-2U}\), and we put \(c^2=1+\ee^{4U}\). For all \(0\le U\le J\), from two independent Ising models to the four-state Potts model, we prove that the correlation of the polarization \(\tau\tau'\) decays as
\[
 \langle\tau_0\tau'_0\,\tau_x\tau'_x\rangle=\abs x^{-2\xP+o(1)},\qquad 2\xP=\frac{\pi}{8\arcsin(c/2)} .
\]
The exponent decreases continuously from \(\frac12\) to \(\frac14\) along the line. This is the value predicted in physics. The polarization in a box of size \(R\) with \(+\) boundary condition is \(R^{-\xP+o(1)}\). From the Gaussian limit of the six-vertex height function, which we take from recent preprints, we compute the exponent of the event that the cluster of the boundary in a percolation of the six-vertex model comes close to a given point. The lattice exponent follows from two inequalities. One of them says that the pair correlation at distance \(\abs x\) and the square of the polarization in a box of size \(\abs x\) differ at most by constant factors. We prove it without a scaling limit, by gluing clusters separately in the two sheets of a random-cluster representation.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The model}\label{ssec:model}

The Ashkin-Teller model \cite{AT} has two spins \(\tau_x,\tau'_x\in\{1,-1\}\) at each vertex \(x\) of the square lattice. A configuration has the weight
\begin{equation}\label{eq:AT}
 \exp\sum_{xy}\bigl(J\,(\tau_x\tau_y+\tau'_x\tau'_y)+U\,\tau_x\tau_y\tau'_x\tau'_y\bigr),
\end{equation}
where the sum is over the edges. We study the part \(U\ge0\) of the self-dual line
\begin{equation}\label{eq:line}
 \sinh2J=\ee^{-2U},\qquad0\le U\le J ,
\end{equation}
on which the model is critical \cite{ADG}. We describe the points of this line by the parameter
\begin{equation}\label{eq:par}
 c=\sqrt{1+\ee^{4U}}\in[\sqrt2,2],\qquad\text{so that}\quad\ee^{4U}=c^2-1,\quad\ee^{4J}=\frac{c+1}{c-1}.
\end{equation}
At \(c=\sqrt2\) we have \(U=0\) and two independent critical Ising models. At \(c=2\) we have \(U=J=\frac14\log3\), and the four pairs \((\tau_x,\tau'_x)\) are the states of the critical four-state Potts model. The \emph{polarization} is the product
\begin{equation}\label{eq:P}
 P(x)=\tau_x\tau'_x .
\end{equation}
Let \(\abs x\) be the distance from \(0\) to \(x\) in the lattice, that is, the number of edges of a shortest path. For real \(n\ge2\) let \(m(n)\) be the expectation of \(P(0)\) in the finite system in which \(\tau_y=\tau'_y=1\) for all \(y\) with \(\abs y\ge\lfloor n\rfloor-1\), and let \(m(n)=1\) for \(n<2\). By Griffiths' inequalities \(m\) does not increase. We write \(\langle\cdot\rangle\) for the limit of these finite systems as \(n\to\infty\), which is the plane measure for functions of \(P\) (see~\eqref{eq:plane}).

The exponents of the line \eqref{eq:line} are predicted in physics \cite{KB,DG}. Both spins \(\tau\) and \(\tau'\) should have the dimension \(\frac18\) at all points. The dimension of the polarization should vary and be equal to
\begin{equation}\label{eq:xP}
 \xP=\frac{\pi}{8\theta}=\frac{\pi}{16\arcsin(c/2)},\qquad\theta=2\arcsin(c/2).
\end{equation}

\subsection{Results}\label{ssec:results}

The first and the third result use the scaling limit of the height function \(h\) of the six-vertex model with \(a=b=1\) and the weight \(c\) of \eqref{eq:par}. Even domains, their boundaries and the boxes \(\Lambda_n\) are defined in Section~\ref{ssec:lattice}. We quote this limit as a theorem.

\begin{gff}[Gaussian limit in domains, from {\cite[Theorem~1.4]{ADHLM}} and the limit in the plane]
Let \(\sqrt2\le c\le2\). Let \(D_n\subset\Lambda_{Kn}\), with \(K\) fixed, be even domains or odd domains such that \(n^{-1}D_n\) converges to a simply connected domain \(\cD\) in the sense of Carath\'eodory, with respect to some point of \(\cD\), and let \(h\) have a constant boundary value in \(D_n\). Then \(h(n\,\cdot)\) minus this constant converges to the Gaussian free field in \(\cD\) with zero boundary values and the variance \(\sigma^2=2/\theta\). This means that its integral against each bounded measurable function with compact support in \(\cD\) converges in law.
\end{gff}

\begin{main}[Exponent]\label{thm:exp}
Let \(\sinh2J=\ee^{-2U}\) and \(0\le U\le J\), that is \(\sqrt2\le c\le2\). Then, as \(\abs x\to\infty\) and as \(R\to\infty\),
\begin{equation}\label{eq:exp}
 \langle\tau_0\tau'_0\,\tau_x\tau'_x\rangle=\abs x^{-2\xP+o(1)},\qquad m(R)=R^{-\xP+o(1)},\qquad 2\xP=\frac{\pi}{8\arcsin(c/2)} .
\end{equation}
\end{main}

The exponent \(2\xP\) is a continuous and strictly decreasing function of \(U\), with the values in Table~\ref{tab:exp}. At \(U=0\), at \(\ee^{4U}=1+\sqrt2\) and at \(U=J\) it was known before (Section~\ref{ssec:earlier}).

\paragraph{The status of Theorem~G.} Averous, Duminil-Copin, He, Lammers and Manolescu \cite{ADHLM} deduce it for every \(c\in[1,2]\) for which the height function in the plane has the Gaussian limit with the variance \(2/\theta\), see \cite[(11)]{ADHLM}. This includes \(c=2\). There are two sources for the limit in the plane.
\begin{itemize}\setlength{\itemsep}{0pt}\setlength{\topsep}{2pt}\setlength{\parskip}{0pt}
\item For \(\sqrt3\le c\le2\) it is a theorem of Duminil-Copin, Kozlowski, Lammers and Manolescu \cite[Theorem~2.8]{DKLM}. For the rotation invariance of the correlations they refer to a paper in preparation. At \(c=2\) this invariance is also proved in a manuscript of the \mbox{OpenAI} Math Release \cite[Theorem~16.1]{OAI223}, see \cite[Section~5]{PeiH}.
\item For \(\sqrt2\le c<2\) it is proved by a different method in another manuscript of the \mbox{OpenAI} Math Release \cite[Theorem~1.1(3)]{OAI225}, in the sense that is required in \cite[(11)]{ADHLM}, namely for the correlations of several height differences. We proved in \cite{PeiU} that the measure in the plane is the same as in \cite{DKLM}.
\end{itemize}
So we use \cite{OAI225} and \cite{PeiU} for \(\sqrt2\le c<\sqrt3\), either source is enough for \(\sqrt3\le c<2\), and we use \cite[Theorem~2.8]{DKLM} at \(c=2\). None of these papers has been refereed. We checked the proofs of the statements that we use with AI assistance. In \cite{ADHLM} some printed proofs need additional arguments, among them those of Lemmas~4.3 and~4.7, of Propositions~10.1 and~10.2 and of the convergence in law in Theorem~1.4. We found such arguments, and with them Theorem~G holds in the form above. They are written out in \cite{PeiN}, except the corrections for Theorem~2.5 and Lemma~4.4 of \cite{ADHLM}, which have not been published. No human referee has checked this. We state our theorems without conditions on this basis.

\begin{table}[t]
\centering\small
\begin{tabular}{@{}lllll@{}}
\toprule
\(c\) & \(\ee^{4U}\) & \(U\) & \(J\) & \(2\xP\)\\
\midrule
\(\sqrt2\) & \(1\) & \(0\) & \(\frac12\log(1+\sqrt2)=0.4407\) & \(1/2\)\\[2pt]
\(\sqrt3\) & \(2\) & \(\frac14\log2=0.1733\) & \(\frac14\log(2+\sqrt3)=0.3292\) & \(3/8\)\\[2pt]
\(\sqrt{2+\sqrt2}\) & \(1+\sqrt2\) & \(\frac14\log(1+\sqrt2)=0.2203\) & \(0.3029\) & \(1/3\)\\[2pt]
\(2\) & \(3\) & \(\frac14\log3=0.2747\) & \(\frac14\log3=0.2747\) & \(1/4\)\\
\bottomrule
\end{tabular}
\caption{The exponent of the polarization at two independent Ising models, at \(c=\sqrt3\), at the parafermionic point and at the four-state Potts model.}
\label{tab:exp}
\end{table}

The next theorem uses no Gaussian limit. The model has a random-cluster representation with two percolations \(\nu,\nu'\) on the same edges, one for each of the spins \(\tau,\tau'\) \cite{PV,CM}. We call \(\nu\) and \(\nu'\) the two \emph{sheets} and define them in Section~\ref{ssec:PV}. The box \(\Lambda_n\) is the ball of radius \(n\) without its four corners. For \(r<R\) let \(\Pi(r,R)\) be the probability that \(\Lambda_r\) is joined to the boundary of \(\Lambda_R\) in \(\nu\) and in \(\nu'\), when this boundary is wired in both sheets.

\begin{main}[Two-sided bounds on the whole line]\label{thm:glue}
Let \(\sinh2J=\ee^{-2U}\) and \(0\le U\le J\). There is a constant \(C\) that depends only on \(U\) such that
\begin{equation}\label{eq:pair}
 C^{-1}\,m(\abs x)^2\ \le\ \langle\tau_0\tau'_0\,\tau_x\tau'_x\rangle\ \le\ m\bigl(\tfrac{\abs x}2-2\bigr)^2\qquad\text{for all }x\ne0,
\end{equation}
\begin{equation}\label{eq:quasi}
 C^{-1}\,m(4r)\,\Pi(r,R)\ \le\ m(R)\ \le\ m(r)\,\Pi(r,R)\qquad\text{for }r\ge C,\ R\ge5r .
\end{equation}
Moreover \(m(n)\le C\,m(2n+4)\) for \(n\ge1\). So the left and the right side of \eqref{eq:pair} differ at most by a constant factor (for \(\abs x<6\) this is trivial).
\end{main}

For the third result we recall that the polarization is \((-1)^{h/2}\) on the even faces, and that it is constant on the clusters of a percolation \(N\) (Section~\ref{sec:model}). For a simply connected domain \(V\) that contains \(0\) let \(\CR(0,V)\) be its conformal radius.

\begin{main}[Boundary cluster at large scales]\label{thm:law}
Let \(\sqrt2\le c\le2\). Let the even domains \(D_n\) and \(\cD\) be as in Theorem~G, with \(0\in\cD\) as the base point of the convergence. Let \(\cC_n\) be the cluster of \(\partial D_n\) in \(N\), and \(\Omega_n\) the component of \(0\) in its complement (Section~\ref{ssec:hole}). Then
\begin{equation}\label{eq:law}
 \log\frac{\CR(0,D_n)}{\CR(0,\Omega_n)}\ \longrightarrow\ \pi\theta\,T\quad\text{in law},
\end{equation}
where \(T\) is the exit time of a standard Brownian motion from \((-1,1)\). For \(D_n=\Lambda_n\) there is a constant \(C\) such that for all \(0<\varepsilon<\frac18\)
\begin{equation}\label{eq:arm}
 C^{-1}\varepsilon^{\xP}\ \le\ \liminf_{n\to\infty}\mu_n[\cC_n\text{ meets }\Lambda_{\varepsilon n}]\ \le\ \limsup_{n\to\infty}\mu_n[\cC_n\text{ meets }\Lambda_{\varepsilon n}]\ \le\ C\,\varepsilon^{\xP},
\end{equation}
where \(\mu_n\) is the law of the model in \(\Lambda_n\) with height \(0\) on the boundary.
\end{main}

Near \(c=\sqrt2\) the Gaussian limit in the plane is also due to Giuliani and Toninelli \cite{GT}, with the variance identified through \cite{DKLM}, see \cite[Section~1.4]{ADHLM}. The manuscript \cite[Propositions~6.13 and~6.14]{OAI233} states it for all \(1<c\le2\). We do not use these two sources.

\subsection{Earlier work}\label{ssec:earlier}

\paragraph{Single points.} For \(U=0\) the polarization is the product of two independent Ising spins. Its correlation is the square of the Ising correlation and has the exponent \(\frac12\), and the limit of the field is known \cite{CHI,JSW}. For the four-state Potts model, \(c=2\), Chen, Duminil-Copin, He, Jacopin, Krachun, Manolescu and Xia proved the limit of the two-point function with the exponent \(\frac14\) \cite[Proposition~1.3]{CDH}, and Chen and Xia treated all correlations and the field \cite{CX}. At \(c=\sqrt{2+\sqrt2}\) Chen and Kong \cite{CK} proved recently that the polarization converges in the plane to the cosine of a Gaussian free field, with the exponent \(\frac13\) for the pair correlation. These results give more than an exponent, but the methods use special properties of the three points, see \cite[Remark~1.9]{CK}.

\paragraph{Intervals.} For \(\sqrt{2+\sqrt2}\le c\le2\) Lis \cite[Theorem~3.4]{Lis21} proved the bound \(\langle P(0)P(x)\rangle\le\abs x^{-\vartheta}\) with some unspecified \(\vartheta(c)>0\). That critical exponents vary continuously on the Ashkin-Teller line is a theorem for small \(U\) and other observables. The exponents \(x_+\) and \(x_-\) of the energy \(\tau_x\tau_y+\tau'_x\tau'_y\) and of the crossover \(\tau_x\tau_y-\tau'_x\tau'_y\) at neighbours \(x,y\) are given by convergent series in the four-spin coupling, and Benfatto, Falco and Mastropietro \cite[Theorem~1.1]{BFM} proved \(x_-=1/x_+\). They mention the polarization as a case that needs new ideas. In the same regime Giuliani, Mastropietro and Toninelli \cite[Theorem~3]{GMT} proved the Gaussian limit of the height of interacting dimers and the decay of its exponentials after averaging the height. They state the decay without averaging as open \cite[Remark~2]{GMT}. The review \cite[Section~6]{Mas} derives the exponent of the polarization near \(U=0\) from the logarithmic growth of the variance, by treating the height difference as exactly Gaussian. We do not regard this as a proof for the lattice polarization. We found no earlier proof of the exponent on an interval of the line.

\paragraph{Conjectures and announcements.} Alcalde L\'opez, Heeney and Lis \cite[(1.12) and Conjecture~1.1]{AHL} state the exponent and the limit of the polarization field in domains as a conjecture for the whole critical line. For the single spin, Aru and Lupu \cite[Theorem~5.17]{AL} computed two-point functions of a continuum construction on a part of the line, and they conjecture that it describes the scaling limit. Averous, Duminil-Copin, Lammers and Manolescu have announced a paper on the conformal invariance of the planar Ashkin-Teller model \cite[Section~1.5.2]{ADHLM}. It was not available when this paper was written, and the announcement does not say whether the polarization is treated. The manuscript \cite[Theorem~2.3]{OAI233} states joint limits of the height and of cluster collections for \(1<c\le2\), among them the convergence of a boundary cluster to a two-valued set of the Gaussian free field. The law in \eqref{eq:law} is that of the conformal radius of such a set. We derive it from Theorem~G and do not use that manuscript, which excludes magnetization fields from its claims.

\paragraph{The representations and their crossings.} The relations between the Ashkin-Teller and the six-vertex and eight-vertex models are classical \cite{Fan,Weg,Bax}. The coupling of the spins, the height and the percolation \(\omega\) that we use is that of Lis \cite{Lis22} and of Glazman and Peled \cite{GP}, and \cite[Proposition~5.1]{Lis22} expresses the correlations of the polarization as connection probabilities. Circuits of \(\omega\) with probabilities bounded from below were obtained in \cite{DKMO,GL}, see \cite[Theorem~16.4 and Corollary~16.6]{DKLM}. For the sheets \(\nu,\nu'\), Rigas \cite[Sections~6 and~7]{Rig} states weakened crossing estimates in strips, which bound one crossing probability from below by a power of another one. We need circuits of one sheet with a probability bounded from below by a constant for all boundary conditions, and we derive them from those of \(\omega\).

\paragraph{Gluing and several arms.} For \(c=2\) and \(c=\sqrt2\) the polarization can be expressed by critical random-cluster models with \(q=4\) and \(q=2\), and there a comparison as in \eqref{eq:pair} should follow by the usual arguments from the quasi-multiplicativity in \cite[Proposition~2.3]{DCM}. At \(c=\sqrt{2+\sqrt2}\) the pair correlation is compared in \cite[Proposition~4.10]{CK} with a two-arm event of the Ising random-cluster model. We found no such comparison for other \(c\). Bounds for several arms in the six-vertex model are known: \cite[Theorems~4.9 and~19.7]{DKLM} bound the probability of many arms of alternating sign, \cite[Proposition~3.5]{OAI233} the number of crossing clusters at one scale, and \cite[Theorem~1.3]{DLQ} the probability of two crossing clusters of double random currents. These are absolute bounds. What we need and prove in Lemma~\ref{lem:two} is a bound for two crossing components relative to the probability of one.

\subsection{Idea of the proof}\label{ssec:idea}

\emph{Large scales.} Given the boundary cluster \(\cC_n\) of \(N\), the height in the hole \(\Omega_n\) has the constant boundary value \(1\) or \(-1\), with equal probabilities, and otherwise a fresh law of the same kind. If \(X\) is a smooth average of \(h\) near \(0\), then \(E[\cos\alpha X]\) in \(D_n\) is \(\cos\alpha\) times the mean of the same quantity in \(\Omega_n\). In the Gaussian limit both are powers of conformal radii, and the equation determines the law \eqref{eq:law}.

\emph{Upper bound.} For \(U\ge0\) all interactions are ferromagnetic. If we wire the boundary of a smaller box, Griffiths' inequality gives \(m(R)\le q\,m(r)\), where \(q\) is the probability that the wired boundary of \(\Lambda_r\) belongs to \(\cC_R\). This is comparable with the arm probability in \eqref{eq:arm}, and we iterate over scales.

\emph{Gluing.} The polarization \(m(R)\) is also the probability that \(0\) is joined to the boundary in \emph{both} sheets \(\nu,\nu'\). For \(U\ge0\) the pair \((\nu,\nu')\) is positively associated. To glue two double connections we do not need a circuit in \(\nu\cap\nu'\). One circuit of \(\nu\) and another circuit of \(\nu'\) are enough. Circuits of one sheet are obtained from circuits of the six-vertex percolation by the following observation (Lemma~\ref{lem:flip}): the correlation of an odd function of \(\tau\) in a set \(A\) with a function in a set \(B\) is at most the probability that \(A\) and \(B\) are joined in \(\nu\).

\emph{Lower bound.} The same lemma for both sheets bounds the mean of every function that is odd under \(P\to-P\) in a box by the probability \(\Pi\) that the box is joined to the boundary in both sheets. We apply it to \(\cos(\pi X/2)\), whose mean is known from the Gaussian limit and is of the order \(\lambda^{-\xP}\) for the ratio \(\lambda\) of the scales. This function depends also on the odd faces, and after averaging over them it is a function of the box alone only if at most one component of the complement of \(\omega\) crosses the annulus around the box. The main technical step is that two such components cost an additional power of the ratio (Lemma~\ref{lem:two}).

\subsection{Inputs}\label{ssec:inputs}

Each result rests on the following statements from other papers.
\begin{itemize}\setlength{\itemsep}{0pt}\setlength{\topsep}{2pt}\setlength{\parskip}{0pt}
\item Theorem~\ref{thm:glue} uses the existence of circuits \cite[Theorem~16.4]{DKLM}, which is deduced there from \cite[Theorem~1.4]{DKMO}, and the infinite-volume limit \cite[Theorem~17.1]{DKLM}. It uses no Gaussian limit.
\item Theorem~\ref{thm:law} uses the circuits and Theorem~G.
\item Theorem~\ref{thm:exp} uses all of these.
\end{itemize}
The status of Theorem~G is described in Section~\ref{ssec:results}. We quote \cite[Theorem~16.4]{DKLM} for each fixed \(c\), so the constants depend on \(c\). The basic properties of the percolations in Section~\ref{sec:model} are also in \cite[Sections~14 and~15]{DKLM}, and we prove them in the form that we need. Apart from this we use the inequalities of Griffiths, Kelly and Sherman \cite{KS}, the FKG inequality \cite{FKG}, the coupling of Edwards and Sokal \cite{ES}, and classical facts on conformal maps \cite{Pom}.

\subsection{What is open}\label{ssec:open}

We do not prove that \(\abs x^{2\xP}\langle P(0)P(x)\rangle\) is bounded above and below. By Theorem~\ref{thm:glue} it would be enough to know this for \(R^{\xP}m(R)\). We also do not treat the correlations of the polarization at several points, or its scaling limit.

\paragraph{Conventions.} From now on the lattice is drawn with the vertices \((i,j)\in\Z^2\), \(i+j\) even, so that \(\abs x\) becomes the maximum norm (Section~\ref{ssec:lattice}). The letter \(c\) without index is the weight in \eqref{eq:par}. The letter \(C\) stands for constants \(\ge1\) that depend only on \(c\) and may change from line to line, and \(C(\kappa)\), \(C_\varepsilon\) for constants that depend also on the argument or index.

\section{The six-vertex height and its percolations}\label{sec:model}

\subsection{Lattices, domains and the height}\label{ssec:lattice}

Let \(\Le\) be the graph with the vertices \((i,j)\in\Z^2\), \(i+j\) even, and \(\Lo\) the graph with the vertices \((i,j)\), \(i+j\) odd. In both graphs the neighbours of \((i,j)\) are the four points \((i\pm1,j\pm1)\). Both graphs are square lattices and dual to each other: each edge \(e\) of \(\Le\) crosses one edge \(e^*\) of \(\Lo\), in the midpoint of both. We regard the points of \(\Z^2\) as the faces of the six-vertex model, whose vertices are these midpoints. The points of \(\Le\) are the \emph{even faces} and those of \(\Lo\) the \emph{odd faces}. We take \(\Le\) as the lattice of the Ashkin-Teller model. Then \(\abs x\) in Section~\ref{sec:intro} is the maximum norm of \(x\in\Le\subset\R^2\). Distances are in this norm if nothing else is said, and \(B_n(z)=z+[-n,n]^2\).

An \emph{even domain} \(D\) consists of a finite self-avoiding circuit \(\partial D\) of \(\Le\) and all that it surrounds. Let \(\Ve(D),\Ee(D)\) be the even faces and the edges of \(\Le\) inside or on \(\partial D\), and \(\Vo(D),\Eo(D)\) the same for \(\Lo\). The map \(e\mapsto e^*\) is a bijection from \(\Ee(D)\setminus\partial D\) to \(\Eo(D)\). We also write \(D\) for the closed region bounded by \(\partial D\). An \emph{odd domain} is defined in the same way with the lattices exchanged. Let \(\Lambda_n\) be the largest even domain in \([-n,n]^2\), \(n\ge2\). Its boundary circuit runs through the vertices with \(\abs x\in\{\lfloor n\rfloor-1,\lfloor n\rfloor\}\).

A \emph{height function} on an even domain \(D\) is a function \(h\) on its faces that is even on \(\Ve(D)\), odd on \(\Vo(D)\), and differs by \(\pm1\) between faces at Euclidean distance \(1\). Put
\begin{equation}\label{eq:Ps}
 P(x)=(-1)^{h(x)/2}\ \ (x\text{ even}),\qquad s(u)=(-1)^{(h(u)-1)/2}\ \ (u\text{ odd}),\qquad h(u)-h(x)=P(x)\,s(u),
\end{equation}
where the last equation is for adjacent \(x\) and \(u\). A function \emph{agrees} on an edge if it has the same value at both ends. For \(e=xy\in\Ee(D)\setminus\partial D\) and \(e^*=uv\) the height takes at most three values around the common midpoint, so \(P\) agrees on \(e\) or \(s\) agrees on \(e^*\), or both. Two even faces that are ends of an edge have the same height if and only if \(P\) agrees there. Let \(\mu_D^+\) be the law of the height functions with \(h=0\) on \(\partial D\), where each pair \((e,e^*)\) contributes
\begin{equation}\label{eq:vweight}
 c\ \text{ if }P\text{ agrees on }e\text{ and }s\text{ agrees on }e^*,\qquad1\ \text{ if exactly one of them agrees}.
\end{equation}
This is the six-vertex model with \(a=b=1\) and the weight \(c\). Let \(\mu_D^-\) be the law with \(h=2\) on \(\partial D\), so that \(P=-\) there. More generally, the \emph{flat law} on an even or odd domain \(V\) with the boundary height \(k\) has \(h=k\) on \(\partial V\) and the weights \eqref{eq:vweight}. Its image under \(h\mapsto2k-h\) is the same law. We put
\begin{equation}\label{eq:m}
 m(n)=\mu^+_{\Lambda_n}[P(0)]\quad(n\ge2).
\end{equation}
Section~\ref{ssec:ATform} shows that this is the function \(m\) of Section~\ref{ssec:model}. All results of this section hold for \(1<c\le2\).

\subsection{Two percolations}\label{ssec:perc}

Given \(h\), we choose for each pair \((e,e^*)\) independently
\begin{equation}\label{eq:coins}
\begin{aligned}
 \omega(e)&=1\text{ if }s\text{ disagrees},&\ \omega(e)&=0\text{ if }P\text{ disagrees},&\ \omega(e)&=1\text{ with probability }\tfrac1c\text{ if both agree},\\
 \eta(e^*)&=1\text{ if }P\text{ disagrees},&\ \eta(e^*)&=0\text{ if }s\text{ disagrees},&\ \eta(e^*)&=1\text{ with probability }\tfrac1c\text{ if both agree}.
\end{aligned}
\end{equation}
All these choices, for \(\omega\) and for \(\eta\), are independent given \(h\). In an even domain we put \(\omega=1\) on \(\partial D\), in an odd domain \(\eta=1\) on the boundary circuit. We identify \(\omega\) and \(\eta\) with the sets of edges with the value \(1\), the \emph{open} edges, and with the union of these edges as segments in the plane. So \(P\) agrees on the edges of \(\omega\) and \(s\) on those of \(\eta\). Let \(\omega^+,\omega^-\) be the open edges between vertices with \(P=+\) and with \(P=-\), and \(\eta^\pm\) the same for \(s\). Finally let
\begin{equation}\label{eq:N}
 N(e)=1-\eta(e^*)\ \text{ for }e\in\Ee(D)\setminus\partial D,\qquad N(e)=1\ \text{ for }e\in\partial D .
\end{equation}
In an odd domain the same definition with the lattices exchanged gives a percolation \(\omega^*\) on \(\Lo\), with \(\omega^*(e^*)=1-\omega(e)\) and the boundary circuit open. We call \((P,\omega)\) the \emph{even data} and \((s,\eta)\) the \emph{odd data}. Exchanging the lattices, which is a translation by one unit, exchanges the two.

By \eqref{eq:vweight} and \eqref{eq:coins} the weight of \((P,s,\eta)\) in \(\mu_D^+\) is
\begin{equation}\label{eq:joint}
 \prod_{\eta(e^*)=1}\one\{s\text{ agrees on }e^*\}\ \prod_{\eta(e^*)=0}\one\{P\text{ agrees on }e\}\,(c-1)^{\one\{s\text{ agrees on }e^*\}} .
\end{equation}

\begin{lemma}\label{lem:markov}
\textup{(a)} Under \(\mu_D^+\) and given the odd data, \(P\) is constant on each cluster of \(N\). It is \(+\) on the cluster \(\cC\) of \(\partial D\), and its values on the other clusters are independent fair signs. So \(\mu_D^+[P(x)]=\mu_D^+[x\in\cC]\ge0\).

\textup{(b)} Let \(\gamma\) be a circuit of \(\Lo\) in \(D\). Given \(\gamma\subset\eta\), the triple \((h-h(\gamma),\omega,\eta)\) inside \(\gamma\) is independent of \((h,\omega,\eta)\) on and outside \(\gamma\). It has the flat law of the odd domain bounded by \(\gamma\), with the boundary height subtracted. Edges of \(\Le\) that cross \(\gamma\) belong to neither side.

Both statements hold with the lattices exchanged, also in odd domains.
\end{lemma}

\begin{proof}
In \eqref{eq:joint} the function \(P\) occurs only in the condition that it agrees on the open edges of \(N\). This gives (a). If \(\gamma\subset\eta\), the factors of the edges of \(\gamma\) in \eqref{eq:joint} do not contain \(P\). So the weight is the product of \(\one\{s\text{ is constant on }\gamma\}\), a factor for the inside and one for the outside. The factor for the inside is the weight of a height function with the constant boundary value \(h(\gamma)\), and it depends only on \(h-h(\gamma)\). The choices of \(\omega\) for the edges that cross \(\gamma\) sum to \(1\).
\end{proof}

We use (b) mostly for a circuit that is found by exploration. If the event that \(\gamma\) is a certain circuit, for instance the outermost circuit of \(\eta\) in some annulus, depends only on the odd data on and outside \(\gamma\) and implies \(\gamma\subset\eta\), then the law inside, given the outside, is flat. For a circuit of \(\omega\) in an even domain, \(P\) is constant on \(\gamma\), and the inside has the law \(\mu^{\pm}\) of the domain \(D_\gamma\) bounded by \(\gamma\), with the sign \(P(\gamma)\).

\subsection{The free law and positive association}\label{ssec:FKG}

For a finite subgraph \(H\) of \(\Le\) or \(\Lo\) let \(\phi_H\) be the law of a pair \((P,\omega)\) of signs on the vertices of \(H\) and a set \(\omega\) of edges on which \(P\) agrees, with
\begin{equation}\label{eq:free}
 \phi_H(P,\omega)\ \propto\ 2^{f(\omega)}\,(c-1)^{\#(\Agr(P)\setminus\omega)},
\end{equation}
where \(\Agr(P)\) is the set of edges of \(H\) on which \(P\) agrees and \(f(\omega)\) is the number of components of the plane minus \(\omega\). By Euler's formula
\begin{equation}\label{eq:euler}
 f(\omega)-1=\#\omega-\#V(H)+\kappa(\omega),
\end{equation}
where \(\kappa(\omega)\) is the number of clusters, isolated vertices included.

\begin{lemma}\label{lem:free}
\textup{(a)} Under \(\mu_D^\pm\) the even data have the law \(\phi_H\) with \(H=(\Ve(D),\Ee(D))\), conditioned on \(P=\pm\) on \(\partial D\) and \(\partial D\subset\omega\). Given them, \(s\) is constant on each component of the complement of \(\omega\) in \(D\), and its values there are independent fair signs.

\textup{(b)} Under \(\mu_D^+\) the odd data have the law \(\phi_H\) with \(H=(\Vo(D),\Eo(D))\). In an odd domain with a flat law the even data strictly inside have the law \(\phi_H\), where \(H\) is the graph of the even faces inside.

\textup{(c)} Let \(B\subset D\) be an even domain. Under \(\mu_D^+[\,\cdot\mid\partial B\subset\omega]\) the odd data outside \(B\) have the law \(\phi_H\), where \(H\) is the part of \((\Vo(D),\Eo(D))\) outside \(B\). Given them, \(P\) is as in Lemma~\textup{\ref{lem:markov}(a)}, where \(\partial B\) is contracted to one vertex of \(N\).
\end{lemma}

\begin{proof}
With the lattices exchanged, \eqref{eq:joint} says that the weight of \((P,s,\omega)\) is \((c-1)^{\#(\Agr(P)\setminus\omega)}\) if \(P\) agrees on \(\omega\) and \(s\) agrees on \(e^*\) for all \(e\notin\omega\), and zero otherwise. For given \((P,\omega)\) the function \(s\) is therefore constant on the components of the complement of \(\omega\) and otherwise free, which gives a factor \(2\) for each bounded component. This proves (a), and in an odd domain also the second statement in (b), because there the component of the boundary circuit has a given sign. For the first statement in (b) we sum \eqref{eq:joint} over \(P\). This gives \(2^{\kappa(N)-1}(c-1)^{\#(\Agr(s)\setminus\eta)}\), where \(\kappa(N)\) counts the clusters of \(N\) with \(\partial D\) as one vertex. The clusters of \(N\) correspond to the components of the complement of \(\eta\), and so \(\kappa(N)=f(\eta)\). For (c) the outside of \(B\) is independent of the inside by Lemma~\ref{lem:markov}(b). The weight outside is \eqref{eq:joint} for the pairs \((e,e^*)\) outside \(B\), times the indicator that \(P\) is constant on \(\partial B\). The sum over \(P\) is as before, with \(\partial B\) as one more contracted vertex, which corresponds to the face of \(H\) that contains \(B\).
\end{proof}

We order the pairs by \((P,\omega)\le(\widetilde P,\widetilde\omega)\) if \(P\le\widetilde P\), \(\omega^+\subset\widetilde\omega^+\) and \(\omega^-\supset\widetilde\omega^-\). \emph{Increasing} refers to this order. A \emph{lattice event} prescribes \(P\) on a set \(B_1\) of vertices and the states of a set \(Q_1\) of edges with both ends in \(B_1\).

\begin{lemma}\label{lem:FKG}
Let \(H\) be a finite subgraph of \(\Le\) or \(\Lo\).

\textup{(a)} The law \(\phi_H\), also conditioned on a lattice event of positive probability, is positively associated: \(E[XY]\ge E[X]E[Y]\) for increasing \(X,Y\).

\textup{(b)} Let some vertices and edges of \(H\) be revealed, such that both ends of each revealed edge are revealed. If \(\zeta\le\widetilde\zeta\) are two configurations of the revealed part, then the law of the rest given \(\zeta\) is stochastically smaller than the law given \(\widetilde\zeta\).
\end{lemma}

\begin{proof}
(a) No vertex is an end of an edge of \(\omega^+\) and of an edge of \(\omega^-\), so \eqref{eq:euler} gives \(f(\omega)=f(\omega^+)+f(\omega^-)-1\). Hence for given \(P\) the sets \(\omega^+\) and \(\omega^-\) are independent. The weight of \(\omega^+\) is proportional to \(2^{\kappa(\omega^+)}(2/(c-1))^{\#\omega^+}\) on the edges between \(+\) vertices. This is a random-cluster model with cluster weight \(2\), also when the states of some edges are given. It is positively associated and increasing in \(P\), because a larger \(P\) only adds edges. In the same way \(\omega^-\) is positively associated and decreasing in \(P\). It remains to show that the law of \(P\) satisfies the FKG lattice condition. The claim then follows by conditioning on \(P\) first.

Let \(A^+(P)\) be the set of edges between \(+\) vertices. Since \(2^{f(\omega^+)}\) is the number of functions \(t\) with values \(\pm1\) on the faces of \(H\) that are constant on the components of the complement of \(\omega^+\), we have
\begin{equation*}
 \sum_{\omega^+}2^{f(\omega^+)}(c-1)^{\#(A^+(P)\setminus\omega^+)}=\text{const}\cdot c^{\#A^+(P)}Z(a^+(P)),\qquad Z(a)=\sum_t\prod_ea_e^{\one\{t\text{ differs across }e\}},
\end{equation*}
where \(a_e^+(P)=\frac1c\) for the edges of \(A^+(P)\) whose state is not given, \(a^+_e=1\) for the edges that are given as open and \(+\), and \(a_e^+=0\) otherwise. Indeed, an edge of \(A^+(P)\) whose state is not given contributes \(1+(c-1)=c\) if \(t\) is the same on both sides of it, and \(1\) if not. For \(e\ne e'\) the derivative \(a_ea_{e'}\partial_{a_e}\partial_{a_{e'}}\log Z\) is the covariance of the two indicators in the ferromagnetic Ising model with the weight \(Z\), and it is \(\ge0\) by Griffiths' inequality. So \(Z(a\vee b)Z(a\wedge b)\ge Z(a)Z(b)\), and \(Z\) is increasing. As \(a^+(P\vee\widetilde P)\ge a^+(P)\vee a^+(\widetilde P)\) and \(a^+(P\wedge\widetilde P)=a^+(P)\wedge a^+(\widetilde P)\), the function \(P\mapsto Z(a^+(P))\) satisfies the lattice condition. The same holds for \(\omega^-\). The remaining factor \(c^{\#A^+(P)+\#A^-(P)}\) is a ferromagnetic Ising weight, because \(c\ge1\).

(b) As \(c>1\), all configurations with \(\omega\subset\Agr(P)\) have positive probability. We go from \(\zeta\) to \(\widetilde\zeta\) in single steps. First we close the edges of \(\omega^-\) in \(\zeta\) that are not in \(\omega^-\) of \(\widetilde\zeta\). Then we turn the vertices that are \(-\) in \(\zeta\) and \(+\) in \(\widetilde\zeta\) into \(+\), one by one. Then we open the missing edges of \(\omega^+\). When the state of an edge is changed, the other revealed data are a lattice event, and (a) shows that the law of the rest does not decrease. When a vertex \(y\) is turned, all revealed edges at \(y\) are closed before and after. A closed edge between two revealed vertices has no influence on the law of the rest, so we can delete these edges from \(H\). In the smaller graph the revealed data without \(y\) are a lattice event, and (a) gives the claim.
\end{proof}

By \eqref{eq:euler} the law of the rest in (b) depends on \(\zeta\) only through
\begin{equation}\label{eq:cut}
\begin{minipage}{0.8\linewidth}
the signs at the revealed ends of the unrevealed edges, and the partition of these ends by the clusters of \(\zeta\).
\end{minipage}
\end{equation}
Lemma~\ref{lem:FKG}(b) also gives monotonicity in the domain. If \(D\subset D'\) are even domains and \(X\) is an increasing function of the even data in \(D\), then
\begin{equation}\label{eq:mono}
 \mu_D^-[X]\le\mu_{D'}^-[X]\le\mu_{D'}^+[X]\le\mu_D^+[X],
\end{equation}
because the laws at both ends belong to the smallest and to the largest data on and outside \(\partial D\). In particular \(\mu_D^+[P(0)]\) does not increase if \(D\) becomes larger.

\subsection{Circuits}\label{ssec:circuits}

By \cite[Theorem~16.4]{DKLM} there is a constant \(p_0>0\) such that for \(n\ge4\), \(z\in\R^2\) and the largest even domain \(D\subset B_{2n}(z)\)
\begin{equation}\label{eq:RSW}
 \mu^-_{D}\bigl[\omega^+\text{ contains a circuit round }B_n(z)\text{ in }B_{2n}(z)\setminus B_n(z)\bigr]\ge p_0,
\end{equation}
and the same holds with \(+\) and \(-\) exchanged. By symmetry this is also true for \(\eta^\pm\) and odd domains.

\begin{lemma}\label{lem:circ}
Let \(H\) be a finite subgraph of \(\Le\), and let the even data have the law \(\phi_H\), possibly conditioned on even data outside \(B_{2n}(z)\) in (a), and inside \(\Lambda_s\) or outside \(\Lambda_{(1+\kappa)s}\) in (c).

\textup{(a)} Let \(n\ge4\), and let \(H\) contain all of \(\Le\) in \(B_{2n}(z)\). Given any even data outside \(B_{2n}(z)\), the probability that \(\omega^+\) contains a circuit round \(B_n(z)\) in \(B_{2n}(z)\setminus B_n(z)\) is at least \(p_0\).

\textup{(b)} Let \(n\ge4\) and \(z_1,\dots,z_k\in\R^2\) with \(\frac54n\le\abs{z_i-z_{i+1}}\le\frac74n\). Any circuits \(\gamma_i\) round \(B_n(z_i)\) in \(B_{2n}(z_i)\setminus B_n(z_i)\) satisfy \(\gamma_i\cap\gamma_{i+1}\ne\emptyset\).

\textup{(c)} Let \(0<\kappa\le1\) and \(s\ge C(\kappa)\), and let \(H\) contain all of \(\Le\) in \(\Lambda_{(1+\kappa)s}\setminus\Lambda_s\). Given any even data inside \(\Lambda_s\) and outside \(\Lambda_{(1+\kappa)s}\), the probability that \(\omega^+\) contains a circuit round \(\Lambda_s\) in \(\Lambda_{(1+\kappa)s}\setminus\Lambda_s\) is at least \(C(\kappa)^{-1}\).

The same holds for \(\omega^-\), and for \(\eta^\pm\) and subgraphs of \(\Lo\).
\end{lemma}

\begin{proof}
(a) The smallest configuration outside the interior of the domain \(D\) in \eqref{eq:RSW} has \(P=-\) everywhere and all edges open. It gives the law \(\mu_D^-\) inside. So Lemma~\ref{lem:FKG}(b) and \eqref{eq:RSW} prove the claim.

(b) The boxes \(B_n(z_i)\) and \(B_n(z_{i+1})\) intersect, so the insides of \(\gamma_i\) and \(\gamma_{i+1}\) intersect. The circuit \(\gamma_{i+1}\) surrounds points at the distance \(\ge\frac94n\) from \(z_i\), so it does not lie inside \(\gamma_i\), and conversely. Two disjoint circuits whose insides intersect would be nested.

(c) We choose \(n\) of order \(\kappa s\) and a closed chain \(z_1,\dots,z_k,z_1\) with steps as in (b) that surrounds \(\Lambda_s\), such that the boxes \(B_{2n}(z_i)\) lie in the annulus, with \(k\le C/\kappa\). The boxes \(B_n(z_i)\) cover the segments of the chain. By (a) and positive association the circuits \(\gamma_i\) of \(\omega^+\) exist for all \(i\) with probability at least \(p_0^k\). A path from \(\Lambda_s\) to the outside of the annulus crosses the chain, hence enters the inside of some \(\gamma_i\) and meets it. So the connected set \(\bigcup\gamma_i\) separates \(\Lambda_s\) from the outside and contains a circuit.
\end{proof}

\begin{lemma}\label{lem:dist}
There are \(C\) and \(a_1>0\) with \(\mu_D^+[\dist(z,\cC)\le\rho]\le C(\rho/d)^{a_1}\) for every even domain \(D\), \(z\in D\), \(d=\dist(z,\partial D)\) and \(\rho\ge1\), where \(\cC\) is the cluster of \(\partial D\) in \(N\).
\end{lemma}

\begin{proof}
A circuit of \(\eta\) round \(B_\rho(z)\) in \(D\) separates this box from \(\cC\). By Lemma~\ref{lem:free}(b) and Lemma~\ref{lem:circ}(c) each dyadic annulus between the radii \(\rho\) and \(d\), except for a bounded number, contains such a circuit with probability at least \(C^{-1}\), given the odd data outside it. We explore these annuli from outside to inside.
\end{proof}

\section{The boundary cluster at large scales}\label{sec:law}

In this section we prove Theorem~\ref{thm:law}. Put \(g=1/(\pi\theta)\), so that \(\xP=\pi^2g/8\) and \(T/g=\pi\theta T\). Let \(\sqrt2\le c\le2\).

\subsection{The hole}\label{ssec:hole}

Let \(D\) be an even domain with \(0\) inside and \(\cC\) the cluster of \(\partial D\) in \(N\). Let \(A\) be the union of the closed squares \(\{z:\abs{z-x}_1\le1\}\) with centres \(x\in\cC\). Their corners are the four odd faces next to \(x\), and their sides are edges of \(\Lo\). If the Euclidean distance from \(0\) to \(\cC\) is at least \(4\), let \(\Omega\) be the component of \(0\) in \(D\setminus A\). We call it the \emph{hole} of \(0\).

\begin{lemma}\label{lem:hole}
\(\partial\Omega\) is a circuit of \(\Lo\) that is contained in \(\eta\), and \(h\) is constant on it, equal to \(1\) or \(-1\). Given \(\Omega\) and \(h(\partial\Omega)\), the law in \(\Omega\) is the flat law of this odd domain.
\end{lemma}

\begin{proof}
Two squares of vertices joined by an edge of \(N\) have a common side, so \(A\) is connected through sides. It contains the squares of \(\partial D\), and so \(\Omega\) is simply connected. If the boundary of \(\Omega\) touched itself at a point \(v\in\Lo\), two of the four squares at \(v\) would belong to \(A\) and lie opposite to each other. A chain of squares of \(A\) with common sides that joins them would give a closed curve through \(v\) that separates the other two squares, which both belong to \(\Omega\). This is impossible, so \(\partial\Omega\) is a circuit. Each of its edges \(e^*\) separates a vertex of \(\cC\) from an interior even face that is not in \(\cC\). So \(N(e)=0\) and \(\eta(e^*)=1\), and \(s\) is constant on \(\partial\Omega\). The height is equal at the ends of an open edge of \(N\), because \(P\) agrees there, and so \(h=0\) on \(\cC\). By \eqref{eq:Ps} we get \(h=s\) on \(\partial\Omega\). The set \(\Omega\) and the sign \(s(\partial\Omega)\) depend only on the odd data on and outside \(\partial\Omega\), and Lemma~\ref{lem:markov}(b) gives the last claim.
\end{proof}

With the lattices exchanged we define in the same way the boundary cluster of \(\omega^*\) in an odd domain with a flat law, and its hole, which is an even domain bounded by a circuit of \(\omega\).

In Theorem~\ref{thm:law}, \(\Omega_n\) is the hole of \(0\) in \(D_n\). By Lemma~\ref{lem:dist} the event that \(0\) has distance less than \(4\) from \(\cC_n\) has probability \(O(n^{-a_1})\). On this event we set \(\log(\CR(0,D_n)/\CR(0,\Omega_n))=\log\CR(0,D_n)\).

\subsection{Smooth averages}\label{ssec:averages}

Let \(\chi\) be a smooth radial probability density on the unit disc and \(\chi_\varepsilon(z)=\varepsilon^{-2}\chi(z/\varepsilon)\). For \(z\in\Z^2\) let \(w_z\) be the integral of \(\chi_\varepsilon\) over the square with centre \(z/n\) and side \(1/n\), and let
\begin{equation}\label{eq:X}
 X_n=\sum_zw_z\,h(z),\qquad\sum_zw_z=1 .
\end{equation}
The Green function of a simply connected domain \(V\) is \(\frac1{2\pi}(-\log\abs{x-y}+q_V(x,y))\), where \(q_V\) is harmonic in both variables and \(q_V(0,0)=\log\CR(0,V)\). The Gaussian free field in \(V\) with the variance \(\sigma^2=2/\theta\) and zero boundary values, integrated against \(\chi_\varepsilon\), therefore has the variance
\begin{equation}\label{eq:var}
 g\Bigl(\log\frac{\CR(0,V)}{\varepsilon}+b\Bigr),\qquad b=-\iint\chi(x)\chi(y)\log\abs{x-y}\,\dd x\,\dd y,\qquad\frac{\sigma^2}{2\pi}=g,
\end{equation}
if \(V\) contains the closed disc of radius \(\varepsilon\) with centre \(0\).

\begin{lemma}\label{lem:uniform}
Let \(\varepsilon,K>0\) and \(\alpha\in\R\) be fixed. As \(n\to\infty\),
\begin{equation}\label{eq:uniform}
 E_O\bigl[\cos(\alpha X_n)\bigr]=\Bigl(\frac{\ee^b\,\CR(0,O)}{\varepsilon n}\Bigr)^{-g\alpha^2/2}+o(1),
\end{equation}
uniformly over all even and odd domains \(O\subset\Lambda_{Kn}\) that contain the Euclidean disc of radius \(\frac32\varepsilon n\) with centre \(0\). Here \(E_O\) is the expectation in the flat law, and the constant boundary height is subtracted from \(h\).
\end{lemma}

\begin{proof}
If this is false, there are \(\delta>0\) and a sequence of domains \(O_n\), for some \(n\to\infty\), for which the difference of both sides is at least \(\delta\). Let \(\varphi_n\) be the conformal map from the unit disc to the inside of \(n^{-1}O_n\) with \(\varphi_n(0)=0\) and \(\varphi_n'(0)=\CR(0,O_n)/n\ge\frac32\varepsilon\). These maps are uniformly bounded, so a subsequence converges locally uniformly to a map that is not constant and hence univalent. So \(n^{-1}O_n\) converges in the sense of Carath\'eodory to a simply connected domain that contains the open disc of radius \(\frac32\varepsilon\), and the conformal radii converge. The union of the unit squares with centres at the faces of \(O_n\) differs from \(O_n\) only within a bounded number of lattice steps from the boundary, so it has the same limit. We may assume that all \(O_n\) are even or that all are odd. By Theorem~G \(X_n\) converges in law to a centred Gaussian variable with the variance \eqref{eq:var}, after the boundary height is subtracted. This contradicts the choice of the sequence.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:law}}\label{ssec:prooflaw}

Let \(\mu_n\) be the law \(\mu^+_{D_n}\). We write \(\EE\) for expectations. Let \(\varrho_n=\log(\CR(0,D_n)/\CR(0,\Omega_n))\ge0\), and let \(d_n\) be the Euclidean distance from \(0\) to \(\cC_n\). On \(\{d_n\ge2\varepsilon n\}\) and for large \(n\) the hole \(\Omega_n\) contains the disc of radius \(\frac32\varepsilon n\). By Lemma~\ref{lem:hole} the variable \(X_n-h(\partial\Omega_n)\) is then symmetric given \(\Omega_n\) and \(h(\partial\Omega_n)=\pm1\), and so the conditional expectation of \(\cos(\alpha X_n)\) is \(\cos\alpha\) times the left side of \eqref{eq:uniform} for \(O=\Omega_n\). We use \eqref{eq:uniform} for \(D_n\) and for \(\Omega_n\), and Lemma~\ref{lem:dist} for the event \(\{d_n<2\varepsilon n\}\). Since \(\CR(0,D_n)/n\to\CR(0,\cD)\), this gives
\begin{equation}\label{eq:balance}
 \Bigl(\frac{\ee^b\CR(0,\cD)}{\varepsilon}\Bigr)^{-g\alpha^2/2}=\cos\alpha\;\EE\Bigl[\Bigl(\frac{\ee^b\CR(0,\Omega_n)}{\varepsilon n}\Bigr)^{-g\alpha^2/2};\,d_n\ge2\varepsilon n\Bigr]+O(\varepsilon^{a_1})+o_n(1).
\end{equation}
Here \(o_n(1)\to0\) as \(n\to\infty\) for fixed \(\varepsilon\) and \(\alpha\), and \(O(\varepsilon^{a_1})\) is uniform in \(n\).

As \(\CR(0,\Omega_n)\) is at least the Euclidean distance from \(0\) to \(\partial\Omega_n\), Lemma~\ref{lem:dist} gives \(\mu_n[\varrho_n>t]\le C'\ee^{-a_1t}\) for all \(t\ge0\) and large \(n\), with \(C'\) independent of \(n\) and \(t\). The event \(\{d_n<4\}\) fits into this bound, because there \(\varrho_n=\log\CR(0,D_n)\) and its probability is \(O(n^{-a_1})\). So the sequence \((\varrho_n)\) is tight, and \(\exp(g\alpha^2\varrho_n/2)\) is uniformly integrable if \(g\alpha^2<a_1\). On \(\{d_n<2\varepsilon n\}\) we have \(\varrho_n\ge\log(1/\varepsilon)-C'\) by Koebe's theorem, so the expectation of \(\exp(g\alpha^2\varrho_n/2)\) on this event is \(O(\varepsilon^{a_1-g\alpha^2/2})\). We multiply \eqref{eq:balance} by \((\ee^b\CR(0,\cD)/\varepsilon)^{g\alpha^2/2}\), take a subsequence with \(\varrho_n\to\varrho\) in law, let \(n\to\infty\) and then \(\varepsilon\to0\). We obtain
\begin{equation}\label{eq:laplace}
 \cos\alpha\;\EE\bigl[\ee^{g\alpha^2\varrho/2}\bigr]=1\qquad\text{for }0<\alpha<\alpha_0,
\end{equation}
with some \(\alpha_0>0\). Since \(\varrho\ge0\) has an exponential moment, \(\EE[\ee^{z\varrho}]\) is analytic in a half plane that contains \(0\), and it is determined by \eqref{eq:laplace}. On the other hand \(\EE[\ee^{zT}]=1/\cos\sqrt{2z}\) for \(0<z<\pi^2/8\). So \(g\varrho\) has the law of \(T\) for every subsequence, and \eqref{eq:law} is proved.

For \eqref{eq:arm} we use
\begin{equation*}
 \Wi[T\ge t]=\frac4\pi\sum_{k\ge0}\frac{(-1)^k}{2k+1}\,\ee^{-(2k+1)^2\pi^2t/8},\qquad\frac8{3\pi}\,\ee^{-\pi^2t/8}\le\Wi[T\ge t]\le\frac4\pi\,\ee^{-\pi^2t/8}\quad(t\ge0),
\end{equation*}
where \(\Wi\) is the law of the Brownian motion. Let \(D_n=\Lambda_n\) and \(\ell_n=\log(\CR(0,\Lambda_n)/(\varepsilon n))\), which tends to \(\log(\CR(0,(-1,1)^2)/\varepsilon)>\log8\). The distances from \(0\) to \(\partial\Omega_n\) and to \(\cC_n\) differ by at most \(2\). By Koebe's theorem \(\CR(0,\Omega_n)\) is between the Euclidean distance from \(0\) to \(\partial\Omega_n\) and four times this distance. If \(\cC_n\) meets \(\Lambda_{\varepsilon n}\), then \(d_n\le\sqrt2\varepsilon n\), and \(\varrho_n\ge\ell_n-\log8\) for large \(n\). If \(\varrho_n\ge\ell_n+\delta\) with some \(\delta>0\), then \(\cC_n\) meets \(\Lambda_{\varepsilon n}\) for large \(n\). So the limits in \eqref{eq:arm} lie between \(\Wi[T/g\ge\ell+\delta]\) and \(\Wi[T/g\ge\ell-\log8]\), \(\ell=\lim\ell_n\). As \(\pi^2g/8=\xP\), both are of the order \(\varepsilon^{\xP}\). \qed

\section{The Ashkin-Teller form and the upper bound}\label{sec:upper}

\subsection{The spins}\label{ssec:ATform}

Let \(D\) be an even domain and let \((P,\omega)\) have the law \(\mu_D^+\) or, for a finite graph \(H\subset\Le\), the law \(\phi_H\). We give every cluster of \(\omega\) an independent fair sign \(\tau\), except that \(\tau=+\) on the cluster of \(\partial D\) in the first case, and we put \(\tau'=P\tau\). By \eqref{eq:free} and \eqref{eq:euler} the weight of \((P,\omega)\) is proportional to \(2^{\kappa(\omega)}2^{\#\omega}(c-1)^{\#(\Agr(P)\setminus\omega)}\). So the weight of \((\tau,\tau')\) is the product over the edges of
\begin{equation}\label{eq:edge}
 c+1\text{ if }\tau\text{ and }\tau'\text{ agree},\qquad c-1\text{ if both disagree},\qquad1\text{ if exactly one agrees}.
\end{equation}
By \eqref{eq:par} these numbers are \(\ee^{2J+U}\), \(\ee^{-2J+U}\) and \(\ee^{-U}\) up to a common factor. So \((\tau,\tau')\) is the Ashkin-Teller model \eqref{eq:AT} with \(\tau=\tau'=+\) on \(\partial D\) or with free boundary condition, and \(P=\tau\tau'\) is its polarization. In particular \eqref{eq:m} agrees with the definition in Section~\ref{ssec:model}. Given the spins, the edges of \(\omega\) are independent, and
\begin{equation}\label{eq:omegagiven}
 \text{an edge is open with probability }\tfrac2{c+1}\text{ if both spins agree on it, and closed otherwise,}
\end{equation}
except that the edges of \(\partial D\) are open in the first case. The weight of an open edge is \(2\cdot\one\{\tau\text{ and }\tau'\text{ agree}\}\). So to condition on some edges being open in \(\omega\) means to make the coupling of \(\tau\) and the coupling of \(\tau'\) on these edges infinite.

As \(D\) grows to \(\Le\), the laws \(\mu_D^+\) and \(\mu_D^-\) of the data in a finite set converge to the same limit \(\mu_{\Z^2}\) \cite[Theorem~17.1]{DKLM}, and
\begin{equation}\label{eq:plane}
 \langle\tau_0\tau'_0\,\tau_x\tau'_x\rangle=\mu_{\Z^2}[P(0)P(x)] .
\end{equation}

\subsection{The upper bound for the pair}\label{ssec:upperpair}

From now on \(\sqrt2\le c\le2\). Then \(J>0\) and \(U\ge0\), and all interactions in \eqref{eq:AT} are products of the spins \(\tau_x,\tau'_x\) with coefficients \(\ge0\). By Griffiths' second inequality the expectation of a product of spins does not decrease if a coupling increases. The \(+\) boundary condition is a limit of positive fields.

\begin{lemma}\label{lem:step1}
Let \(D\) be an even domain and \(D_1,\dots,D_k\subset D\) disjoint even domains with \(x_i\in D_i\), and let \(W=\{\partial D_1,\dots,\partial D_k\subset\omega\}\). Then \(\mu_D^+[\prod_iP(x_i)]\le\mu_D^+[\prod_iP(\partial D_i)\mid W]\prod_i\mu^+_{D_i}[P(x_i)]\).
\end{lemma}

\begin{proof}
By Griffiths' inequality and the last remark in Section~\ref{ssec:ATform} the left side is at most \(\mu_D^+[\prod_iP(x_i)\mid W]\). Given \(W\) and the signs \(P(\partial D_i)\), the insides of the \(D_i\) are independent with the laws \(\mu_{D_i}^{\pm}\) by Lemma~\ref{lem:markov}(b), and \(\mu_{D_i}^\pm[P(x_i)]=\pm\mu_{D_i}^+[P(x_i)]\).
\end{proof}

For \(x\in\Le\), \(\abs x\ge5\), let \(n=\lceil\abs x/2\rceil-1\). The domains \(\Lambda_n\) and \(x+\Lambda_n\) are disjoint, and Lemma~\ref{lem:step1} gives \(\mu_D^+[P(0)P(x)]\le m(n)^2\le m(\frac{\abs x}2-2)^2\) for large \(D\). For \(\abs x<5\) the right side is \(1\). With \eqref{eq:plane} this is the upper bound in \eqref{eq:pair}.

\subsection{The upper bound for the box}\label{ssec:upperbox}

\begin{lemma}\label{lem:wire}
Let \(s\ge C\), let \(E_0\) be a connected set of edges of \(\Lambda_s\), and \(p=\mu^+_{\Lambda_{2s}}[E_0\subset\omega^+]\). Then \(C^{-1}p\le\mu_D^+[E_0\subset\omega]\le2p\) for every even domain \(D\supset\Lambda_{2s}\).
\end{lemma}

\begin{proof}
If \(E_0\subset\omega\), then \(P\) is constant on \(E_0\). By \eqref{eq:mono} \(\mu_D^+[E_0\subset\omega^+]\le p\) and \(\mu_D^+[E_0\subset\omega^-]\le\mu_D^-[E_0\subset\omega^-]\le p\). By Lemma~\ref{lem:circ}(c), under \(\mu_D^+\) there is with probability at least \(C^{-1}\) a circuit of \(\omega^+\) round \(\Lambda_s\) in \(\Lambda_{2s}\setminus\Lambda_s\). Let \(\gamma\) be the outermost one. Given \(\gamma\) and the data outside, \(E_0\subset\omega^+\) has probability at least \(p\) by \eqref{eq:mono}, because \(D_\gamma\subset\Lambda_{2s}\).
\end{proof}

\begin{proposition}\label{prop:upper}
Let \(\sqrt2\le c\le2\).

\textup{(a)} There is \(C\) such that for \(r\ge C\) and \(R\ge8r\)
\begin{equation}\label{eq:step}
 m(R)\le C\,m(r)\,\mu^+_{\Lambda_R}[\cC\text{ meets }\Lambda_{4r}].
\end{equation}
\textup{(b)} We have \(m(R)\le R^{-\xP+o(1)}\) and \(\langle P(0)P(x)\rangle\le\abs x^{-2\xP+o(1)}\).
\end{proposition}

\begin{proof}
(a) Let \(\mu=\mu^+_{\Lambda_R}\), \(W=\{\partial\Lambda_r\subset\omega\}\) and \(\mu_W=\mu[\,\cdot\mid W]\). By Lemma~\ref{lem:step1} \(m(R)\le q\,m(r)\) with \(q=\mu_W[P(\partial\Lambda_r)]\). By Lemma~\ref{lem:free}(c) \(q\) is the probability under \(\mu_W\) that \(\partial\Lambda_r\) belongs to the cluster of \(\partial\Lambda_R\) in \(N\), where \(\partial\Lambda_r\) is contracted. So \(q\le\mu_W[G]\), where \(G\) is the event that the edges of \(N\) outside \(\Ee(\Lambda_{4r})\) join \(\partial\Lambda_R\) to \(\Lambda_{4r}\). This event depends only on the odd data outside \(\Lambda_{4r}\). We show that \(\mu_W[G]\le C\mu[G]\).

Given these data, by Lemma~\ref{lem:free}(c) and Lemma~\ref{lem:circ}(c) there is with \(\mu_W\)-probability at least \(C^{-1}\) a circuit of \(\eta\) in \(\Lambda_{4r}\setminus\Lambda_{3r}\) round \(\Lambda_{3r}\). Given the outermost such circuit and the odd data outside, the law inside is flat, conditioned on \(W\) (Lemma~\ref{lem:markov}(b)). There the even data have a law \(\phi_H\), conditioned on \(W\) (Lemma~\ref{lem:free}(b)). By Lemma~\ref{lem:circ}(c), given all even data in \(\Lambda_{2r}\), there is with probability at least \(C^{-1}\) a circuit of \(\omega\) in \(\Lambda_{3r}\setminus\Lambda_{2r}\) round \(\Lambda_{2r}\). So
\begin{equation*}
 \mu_W[G]\le C\sum_\gamma\mu_W[G,\gamma]=C\sum_\gamma\frac{\mu[G,\gamma]\;\mu^+_{D_\gamma}[W]}{\mu[W]},
\end{equation*}
where \(\gamma\) stands for the event that \(\gamma\) is the outermost circuit of \(\omega\) in \(\Lambda_{3r}\setminus\Lambda_{2r}\) round \(\Lambda_{2r}\). For the equality we used Lemma~\ref{lem:markov}(b) for \(\gamma\subset\omega\): the event \(G\cap\gamma\) depends on the data on and outside \(\gamma\), and the probability of \(W\) inside does not depend on the sign \(P(\gamma)\).

By Lemma~\ref{lem:wire} with \(E_0=\partial\Lambda_r\), the quotient \(\mu^+_{D_\gamma}[W]/\mu[W]\) is at most \(C\). So \(\mu_W[G]\le C\mu[G]\).

(b) By (a) and \eqref{eq:arm} with \(\varepsilon=4/\lambda\) there is a constant \(C\) that does not depend on \(\lambda\) with
\begin{equation*}
 m(\lambda r)\le C\lambda^{-\xP}m(r)\qquad\text{for }\lambda\ge64\text{ and }r\ge r_0(\lambda).
\end{equation*}
We iterate this. As \(m\) does not increase, \(\limsup_{R\to\infty}\log m(R)/\log R\le-\xP+\log C/\log\lambda\), and \(\lambda\) can be as large as we like. The bound for the pair follows from the upper bound in \eqref{eq:pair}.
\end{proof}

\section{Two sheets and gluing}\label{sec:sheets}

In this section \(\sqrt2\le c\le2\), and Theorem~G is not used.

\subsection{The sheets and the flip lemma}\label{ssec:PV}

Put \(a_{00}=c-1\), \(a_{10}=a_{01}=2-c\) and \(a_{11}=2(c-1)\). These numbers are \(\ge0\), and the weight \eqref{eq:edge} of an edge is
\begin{equation*}
 a_{00}+a_{10}\one\{\tau\text{ agrees}\}+a_{01}\one\{\tau'\text{ agrees}\}+a_{11}\one\{\tau\text{ and }\tau'\text{ agree}\}.
\end{equation*}
Following \cite{PV,CM} we introduce two percolations \(\nu,\nu'\) on the edges, such that \((\tau,\tau',\nu,\nu')\) has the weight
\begin{equation}\label{eq:PV}
 \prod_ea_{\nu(e)\nu'(e)}\,\one\{\nu(e)=1\Rightarrow\tau\text{ agrees on }e\}\,\one\{\nu'(e)=1\Rightarrow\tau'\text{ agrees on }e\}.
\end{equation}
Given the spins, \((\nu,\nu')\) and \(\omega\) are chosen independently. Let \(\QQ_D\) be the joint law of \((\tau,\tau',\omega,\nu,\nu')\) with \(\tau=\tau'=+\) on \(\partial D\), and \(\QQ^0_H\) the law on a finite graph \(H\) with free boundary condition. In \(\QQ_D\) the circuit \(\partial D\) is regarded as wired in both sheets. Given \((\nu,\nu')\), the spin \(\tau\) is constant on the clusters of \(\nu\), it is \(+\) on the cluster of \(\partial D\), and its other values are independent fair signs. The same holds for \(\tau'\) and \(\nu'\), and \(\tau,\tau'\) are independent given \((\nu,\nu')\). So for even domains \(D\)
\begin{equation}\label{eq:sheetm}
 \mu_D^+[P(x)]=\QQ_D[x\joined{}\partial D\text{ in }\nu\text{ and in }\nu'],\qquad\mu_D^+[P(0)P(x)]=\QQ_D[0\joined{}x\text{ in }\nu\text{ and in }\nu'].
\end{equation}
For a set \(A\) of vertices let \(E(A)\) be the set of the edges with both ends in \(A\), and
\begin{equation*}
 \Pi_D(A)=\QQ_D[A\joined{}\partial D\text{ in }\nu\text{ and in }\nu'],\qquad\Pi(r,R)=\Pi_{\Lambda_R}(\Lambda_r).
\end{equation*}

\begin{lemma}\label{lem:sheetFKG}
On every finite graph the law of \((\nu,\nu')\) is positively associated, also given the states of some edges. It increases stochastically if vertices are wired or edges are opened in one or both sheets, and decreases if edges are closed.
\end{lemma}

\begin{proof}
The weight of \((\nu,\nu')\) is \(2^{\kappa(\nu)+\kappa(\nu')}\prod_ea_{\nu(e)\nu'(e)}\), where \(\kappa\) counts clusters. The function \(2^\kappa\) satisfies the FKG lattice condition \cite{Gri}. The factor of one edge satisfies it if and only if \(a_{00}a_{11}\ge a_{10}a_{01}\), that is \(2(c-1)^2\ge(2-c)^2\), and this is equivalent to \(c\ge\sqrt2\). So the first claim is the FKG inequality. Wiring multiplies the weight by an increasing function, up to a constant. The statement on edges is the first claim. For \(c=2\), where \(\nu=\nu'\), edges are opened and closed in both sheets together.
\end{proof}

\begin{lemma}[Flip lemma]\label{lem:flip}
Let \(A,B\subset\Ve(D)\) be disjoint, with \(A\cap\partial D=\emptyset\). Let \(F\) be a function of \(\tau,\tau'\) on \(A\) and \(\omega\) on \(E(A)\), and \(G\) one of \(\tau,\tau'\) on \(B\) and \(\omega\) on \(E(B)\), with \(\abs F,\abs G\le1\).

\textup{(a)} If \(F\) is odd under \(\tau\to-\tau\) for fixed \(\tau'\) and \(\omega\), then \(\bigl|\QQ_D[FG]\bigr|\le\QQ_D[A\joined{}B\cup\partial D\text{ in }\nu]\).

\textup{(b)} If \(F,G\) depend on the spins only through \(P=\tau\tau'\), and \(F\) is odd under \(P\to-P\) for fixed \(\omega\), then
\begin{equation*}
 \bigl|\QQ_D[FG]\bigr|\le\QQ_D\bigl[A\joined{}B\cup\partial D\text{ in }\nu\text{ and in }\nu'\bigr].
\end{equation*}
The same holds for \(\QQ^0_H\) without \(\partial D\). The set \(B\) can be empty, with \(G=1\).
\end{lemma}

\begin{proof}
(a) Let \(Z\) be the event that \(A\) is not joined to \(B\cup\partial D\) in \(\nu\). On \(Z\) we flip \(\tau\) on all clusters of \(\nu\) that meet \(A\). By \eqref{eq:PV} this preserves the law of \((\tau,\tau',\nu,\nu')\) on \(Z\). All of \(A\) is flipped and nothing of \(B\). So the edges of \(E(A)\) and \(E(B)\) on which both spins agree remain the same, and with them the conditional law \eqref{eq:omegagiven} of \(\omega\) on \(E(A)\cup E(B)\). Since \(F\) changes its sign and \(G\) does not, \(\QQ_D[FG;Z]=0\).

(b) Now \(F\) is odd under \(\tau\to-\tau\) and also under \(\tau'\to-\tau'\). Let \(Z'\) be the event \(Z\) for \(\nu'\). Both events depend only on \((\nu,\nu')\), and both flips preserve them. So \(\QQ_D[FG;Z]=0\) and \(\QQ_D[FG;Z^c\cap Z']=0\).
\end{proof}

\subsection{Circuits of one sheet}\label{ssec:crossings}

\begin{lemma}\label{lem:tube}
Let \(k\ge4\), \(l\ge4\) and \(x_i=(\frac32il,0)\) for \(0\le i\le k\), and let \(H\) be the graph of the largest even domain in \([-2l-4,\frac32kl+2l+4]\times[-2l-4,2l+4]\). Then
\begin{equation*}
 \QQ^0_H\bigl[B_{2l}(x_0)\joined{}B_{2l}(x_k)\text{ in }\nu\bigr]\ge C(k)^{-1}.
\end{equation*}
The same holds for \(\nu'\), for translated graphs and for vertical ones.
\end{lemma}

\begin{proof}
Under \(\QQ^0_H\) the pair \((P,\omega)\) has the law \(\phi_H\) (Section~\ref{ssec:ATform}). By Lemma~\ref{lem:circ}(a) and positive association, with probability at least \(p_0^{k+1}\) there are circuits \(\gamma_i\) of \(\omega^+\) round \(B_l(x_i)\) in \(B_{2l}(x_i)\setminus B_l(x_i)\) for all \(i\). By Lemma~\ref{lem:circ}(b) their union is connected. Let \(A\) and \(B\) be the sets of the even faces in \(B_{2l}(x_0)\) and \(B_{2l}(x_k)\). They are disjoint. Let \(F\) be the value of \(\tau\) on the outermost circuit of \(\omega\) in \(E(A)\) that surrounds \(B_l(x_0)\), and \(F=0\) if there is none, and let \(G\) be the same for \(B\) and \(x_k\). Given \((P,\omega)\), the spin \(\tau\) is an independent fair sign on each cluster of \(\omega\). So \(\QQ^0_H[FG]\) is the probability that both circuits exist and are joined in \(\omega\). This happens if all \(\gamma_i\) exist, because the connected set \(\bigcup\gamma_i\) has points on or inside each of the two outermost circuits and points outside. Lemma~\ref{lem:flip}(a) gives the claim.
\end{proof}

\begin{corollary}\label{cor:sheetcirc}
\textup{(a)} Let \(0<\kappa\le1\) and \(s\ge C(\kappa)\), and let the graph contain all of \(\Le\) in \(\Lambda_{(1+\kappa)s}\setminus\Lambda_s\). Given any states of the edges outside this annulus in both sheets, and with any wiring there, \(\nu\) contains a circuit round \(\Lambda_s\) in the annulus with probability at least \(C(\kappa)^{-1}\).

\textup{(b)} Let \(K\ge3\), \(r\ge C(K)\) and \(3r\le\abs x\le Kr\), and let the graph contain all of \(\Le\) at distance at most \(2r\) from the segment from \(0\) to \(x\). Then \(\Lambda_r\) and \(x+\Lambda_r\) are joined in \(\nu\) with probability at least \(C(K)^{-1}\), given any states of the other edges.
\end{corollary}

\begin{proof}
(a) Let \(l=\kappa s/20\), so that the annulus has the width \(20l\). Along each of its four sides we place a graph as in Lemma~\ref{lem:tube}, whose axis has the distance \(10l\) from both boundaries of the annulus and whose two end balls have their centres at a distance between \(\frac92l\) and \(\frac{11}2l\) beyond the axes of the two perpendicular graphs. The four graphs lie in the annulus, and \(k\le C/\kappa\). A path in \(\nu\) that joins the two end balls in one of them crosses both perpendicular graphs from side to side. So four such paths meet near the four corners and contain a circuit. By Lemma~\ref{lem:sheetFKG} we can close all other edges and multiply the four probabilities.

(b) Let \(n=r/4\). There are points \(z_0=0,z_1,\dots,z_k=x\) of \(\Le\) at bounded distance from the segment, with \(\frac54n\le\abs{z_i-z_{i+1}}\le\frac74n\) and \(k\le C(K)\). By (a), \(\nu\) contains with probability at least \(C(K)^{-1}\) for all \(i\) a circuit round \(B_n(z_i)\) in \(B_{2n}(z_i)\setminus B_n(z_i)\). Their union is connected by Lemma~\ref{lem:circ}(b), and it meets \(\Lambda_r\) and \(x+\Lambda_r\).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:glue}}\label{ssec:glue}

The upper bound in \eqref{eq:pair} was proved in Section~\ref{ssec:upperpair}.

\emph{Upper bound in \eqref{eq:quasi}.} If \(0\) is joined to \(\partial\Lambda_R\) in both sheets, then \(\Lambda_r\) is joined to \(\partial\Lambda_R\) in both, which depends only on the edges outside \(E(\Lambda_r)\), and \(0\) is joined to \(\partial\Lambda_r\) in both sheets inside \(\Lambda_r\). Given the states of the edges outside, the last event has probability at most \(m(r)\), as we see by wiring \(\partial\Lambda_r\).

\emph{Lower bound in \eqref{eq:quasi}.} Let \(D\) be an even domain that contains \(\Lambda_{4r}\), and let \(Q_1\) be the event that \(0\) is joined to \(\partial\Lambda_{2r}\) in both sheets. We first show
\begin{equation}\label{eq:Q1}
 \QQ_D[Q_1]\ge C^{-1}m(4r).
\end{equation}
Let \(\gamma\) be the outermost circuit of \(\omega\) in \(\Lambda_{4r}\setminus\Lambda_{2r}\) round \(\Lambda_{2r}\), and \(G=P(\gamma)\), \(G=0\) if there is none. By Lemma~\ref{lem:flip}(b) with \(A=\{0\}\), \(F=P(0)\) and \(B=\Ve(\Lambda_{4r})\setminus\Ve(\Lambda_{2r})\) we have \(\QQ_D[Q_1]\ge\mu_D^+[P(0)G]\). Given \(\gamma\) and the data outside, the law inside is \(\mu^{\pm}_{D_\gamma}\) with the sign \(P(\gamma)\). So the conditional mean of \(P(0)G\) is \(\mu_{D_\gamma}^+[P(0)]\ge m(4r)\) by \eqref{eq:mono}, and \(\gamma\) exists with probability at least \(C^{-1}\) by Lemma~\ref{lem:circ}(c).

Now let \(D=\Lambda_R\). Let \(Q_2\) be the event that \(\nu\) contains a circuit round \(\Lambda_r\) in \(\Lambda_{2r}\setminus\Lambda_r\) and \(\nu'\) contains one too, and \(Q_3\) the event that \(\Lambda_r\) is joined to \(\partial\Lambda_R\) in both sheets. On \(Q_1\cap Q_2\cap Q_3\) the circuit of \(\nu\) meets the paths of \(\nu\) for \(Q_1\) and for \(Q_3\), and the circuit of \(\nu'\) meets the paths of \(\nu'\). So \(0\) is joined to \(\partial\Lambda_R\) in both sheets. The two circuits can be different. The three events are increasing, and Lemma~\ref{lem:sheetFKG}, Corollary~\ref{cor:sheetcirc}(a), \eqref{eq:Q1} and \eqref{eq:sheetm} give \(m(R)\ge C^{-1}m(4r)\Pi(r,R)\).

\emph{Lower bound in \eqref{eq:pair}.} Let \(\abs x\ge C\) and \(r=\abs x/16\), and let \(D\) be a large even domain. We consider the following increasing events: \(0\) is joined to \(\partial\Lambda_{2r}\) in both sheets, and \(x\) to \(x+\partial\Lambda_{2r}\) in both; each sheet contains circuits round \(\Lambda_r\) in \(\Lambda_{2r}\setminus\Lambda_r\) and round \(x+\Lambda_r\) in \(x+(\Lambda_{2r}\setminus\Lambda_r)\); each sheet joins \(\Lambda_r\) to \(x+\Lambda_r\). On their intersection \(0\) and \(x\) are joined in both sheets. By \eqref{eq:Q1} each of the first two events has probability at least \(C^{-1}m(\abs x/4)\ge C^{-1}m(\abs x)\), and the others have probability at least \(C^{-1}\) by Corollary~\ref{cor:sheetcirc}. So \(\mu_D^+[P(0)P(x)]\ge C^{-1}m(\abs x)^2\), and \eqref{eq:plane} gives the claim as \(D\) grows. For each of the finitely many other \(x\) we open a path from \(0\) to \(x\) in both sheets. This has a probability bounded from below uniformly in \(D\), because \(a_{11}>0\).

\emph{Doubling.} For bounded \(n\) the bound \(m(n)\le C\,m(2n+4)\) is trivial. For the other \(n\) let \(r=n/4\) and \(R=2n+4\). By \eqref{eq:quasi} \(m(R)\ge C^{-1}m(n)\,\Pi(r,R)\), and it remains to show \(\Pi(r,R)\ge C^{-1}\). We take \(y\in\Le\) with \(R+r<\abs y\le11r\) and the domain \(\Lambda_{4R}\). By Corollary~\ref{cor:sheetcirc}(b) and Lemma~\ref{lem:sheetFKG}, \(\Lambda_r\) and \(y+\Lambda_r\) are joined in both sheets with probability at least \(C^{-1}\). Then \(\Lambda_r\) is joined to \(\partial\Lambda_R\) in both sheets by edges of \(\Lambda_R\). Given the states of the other edges, this has probability at most \(\Pi(r,R)\), as we see by wiring \(\partial\Lambda_R\). \qed

\subsection{Decoupling, and an upper bound for \texorpdfstring{\(\Pi\)}{Pi}}\label{ssec:decoupling}

\begin{lemma}\label{lem:decouple}
Let \(s\ge C\).

\textup{(a)} If \(D\supset\Lambda_{4s}\) and \(\mathcal E\) is an event of the even data in \(\Lambda_s\), then \(\mu_D^+[\mathcal E\mid\text{even data outside }\Lambda_{3s}]\le C\mu^+_{\Lambda_{4s}}[\mathcal E]\).

\textup{(b)} If \(D\supset\Lambda_{2s}\) and \(W=\{\nu=\nu'=1\text{ on }E(\Lambda_s)\}\), then \(\QQ_D[\Lambda_{2s}\joined{}\partial D\text{ in }\nu\text{ and in }\nu'\mid W]\le C\,\Pi_D(\Lambda_{2s})\).

\textup{(c)} If \(D\supset\Lambda_{2s}\), then \(\Pi_D(\Lambda_s)\le C\mu_D^+[\cC\text{ meets }\Lambda_{2s}]\), where \(\cC\) is the cluster of \(\partial D\) in \(N\).
\end{lemma}

\begin{proof}
(a) Let \(\cF\) be the even data outside \(\Lambda_{3s}\). By Lemma~\ref{lem:circ}(c), given \(\cF\) and the even data in \(\Lambda_s\), \(\omega\) has with probability at least \(C^{-1}\) a circuit round \(\Lambda_s\) in \(\Lambda_{2s}\setminus\Lambda_s\). The event that \(\gamma\) is the innermost one depends on the data on and inside \(\gamma\). So
\begin{equation*}
 \mu_D^+[\mathcal E\mid\cF]\le C\sum_{\gamma,\,\pm}\mu_D^+[\gamma\subset\omega^\pm\mid\cF]\;\mu^\pm_{D_\gamma}[\mathcal E,\ \gamma\text{ innermost}],
\end{equation*}
and the same sum with \(\mu^+_{\Lambda_{4s}}[\gamma\subset\omega^\pm]\) as first factor is at most \(\mu^+_{\Lambda_{4s}}[\mathcal E]\). It remains to compare these factors. By Lemma~\ref{lem:FKG}(b) \(\mu_D^+[\gamma\subset\omega^\pm\mid\cF]\le\mu^\pm_{\Lambda_{3s}}[\gamma\subset\omega^\pm]\). Under \(\mu^+_{\Lambda_{4s}}\) and for each of the two signs, \(\omega^\pm\) has with probability at least \(C^{-1}\) a circuit round \(\Lambda_{2s}\) in \(\Lambda_{3s}\setminus\Lambda_{2s}\). Given the outermost one, \(\gamma'\), the probability of \(\gamma\subset\omega^\pm\) is \(\mu^\pm_{D_{\gamma'}}[\gamma\subset\omega^\pm]\ge\mu^\pm_{\Lambda_{3s}}[\gamma\subset\omega^\pm]\) by \eqref{eq:mono}.

(b) The event \(Y=\{\Lambda_{2s}\joined{}\partial D\text{ in both sheets}\}\) depends only on the edges outside \(E(\Lambda_{2s})\), so \(\QQ_D[W\mid Y]\le\QQ_{\Lambda_{2s}}[W]\) by wiring \(\partial\Lambda_{2s}\). Hence \(\QQ_D[Y\mid W]\le\Pi_D(\Lambda_{2s})\,\QQ_{\Lambda_{2s}}[W]/\QQ_D[W]\). By \eqref{eq:omegagiven} and \eqref{eq:PV} both \(\QQ_D[W]\) and \(\mu_D^+[E(\Lambda_s)\subset\omega]\) are multiples of the partition function in which \(\Lambda_s\) is contracted, and their quotient is \((a_{11}/2)^{\#E(\Lambda_s)}\) for all \(D\). So the last fraction is \(\mu^+_{\Lambda_{2s}}[E(\Lambda_s)\subset\omega]/\mu_D^+[E(\Lambda_s)\subset\omega]\), and it is bounded by Lemma~\ref{lem:wire}.

(c) Let \(\gamma\) be the innermost circuit of \(\omega\) round \(\Lambda_s\) in \(\Lambda_{2s}\setminus\Lambda_s\), and \(Y=P(\gamma)\), \(Y=0\) if there is none. Given \(\gamma\subset\omega\), the event that \(\gamma\) is innermost depends on the data inside, which are independent of the outside up to the sign \(P(\gamma)\), and it does not depend on this sign. So \(\mu_D^+[Y]=\sum_\gamma\mu_D^+[\gamma\text{ innermost}]\,q(\gamma)\) with
\begin{equation}\label{eq:q}
 q(\gamma)=\mu_D^+[P(\gamma)\mid\gamma\subset\omega]=\QQ_D[\gamma\joined{}\partial D\text{ in }\nu\text{ and in }\nu'\mid\nu=\nu'=1\text{ on }\gamma].
\end{equation}
The second equality holds because both conditions contract \(\gamma\). A path from \(\Lambda_s\) to \(\partial D\) meets \(\gamma\), so \(q(\gamma)\ge\Pi_D(\Lambda_s)\) and \(\mu_D^+[Y]\ge C^{-1}\Pi_D(\Lambda_s)\). On the other hand, if \(\cC\) does not meet \(\Lambda_{2s}\), then the hole \(\Omega\) of \(0\) contains \(\Lambda_{2s}\). By Lemma~\ref{lem:hole} and Lemma~\ref{lem:free}(b) the even data in \(\Omega\) are then symmetric under \(P\to-P\), and \(Y\) is an odd function of them. So \(\mu_D^+[Y]\le\mu_D^+[\cC\text{ meets }\Lambda_{2s}]\).
\end{proof}

\section{Boxes without a circuit of \texorpdfstring{\(\omega\)}{omega}}\label{sec:onearm}

In this section \(\sqrt2\le c\le2\). Let \(\mathrm A(r,s)\) be the event that \(\omega\) contains no circuit round \(\Lambda_r\) in \(\Lambda_s\). We show that its probability is at most \((r/s)^{\xP}\) up to a small loss.

A \emph{flat domain} is an even or odd domain \(V\) with \(0\) inside and a flat law, which we denote by \(\mu_V\). Its boundary cluster is taken in \(N\) if \(V\) is even and in \(\omega^*\) if \(V\) is odd. Let \(V'\) be the hole of \(0\) of the boundary cluster (Section~\ref{ssec:hole}), and \(V'=\emptyset\) if the boundary cluster has a point at Euclidean distance less than \(4\) from \(0\). Let \(d(V)\) be the distance from \(0\) to the complement of \(V\), and \(d(\emptyset)=0\).

\begin{lemma}\label{lem:step}
There is \(C\) such that for every \(\lambda\) there is \(R_0(\lambda)\) with the following property. If \(R\ge R_0(\lambda)\) and \(V\subset\Lambda_R\) is a flat domain with \(d(V)\ge R/\lambda\), then \(V'=\emptyset\) or \(\CR(0,V')\le\frac12\CR(0,V)\) with probability at least \(C^{-1}\), and
\begin{equation*}
 \mu_V[d(V')\le\rho]\le C\Bigl(\frac\rho{d(V)}\Bigr)^{\xP}\qquad\text{for }\frac R\lambda\le\rho\le d(V).
\end{equation*}
\end{lemma}

\begin{proof}
Let \(\varrho_V=\log(\CR(0,V)/\CR(0,V'))\), and \(\varrho_V=\log\CR(0,V)\) if \(V'=\emptyset\). Rescaled by \(R\), the domains \(V\) lie in \([-1,1]^2\) and contain a disc of radius \(1/\lambda\). So every sequence of them has a subsequence that converges in the sense of Carath\'eodory to a simply connected domain. Theorem~\ref{thm:law} gives \(\varrho_V\to T/g\) in law along it. For odd \(V\) the proof of Theorem~\ref{thm:law} applies with the two lattices exchanged, since Lemma~\ref{lem:uniform} holds for even and for odd domains. As the limit law is continuous and always the same, the distribution functions of \(\varrho_V\) and \(T/g\) differ by at most \(\delta\), uniformly in \(V\), if \(R\ge R_0(\lambda,\delta)\). By Koebe's theorem \(\CR(0,V)\ge d(V)\) and \(\CR(0,V')\le4\sqrt2\,d(V')\). So \(d(V')\le\rho\) implies \(\varrho_V\ge\log(d(V)/(4\sqrt2\rho))\), which has probability at most \(\frac4\pi(4\sqrt2\rho/d(V))^{\xP}+\delta\). We take \(\delta\le1/\lambda\) and \(\delta\le\frac12\Wi[T/g\ge\log2]\). As \(\xP<1\), we have \((\rho/d(V))^{\xP}\ge\rho/d(V)\ge1/\lambda\).
\end{proof}

\begin{lemma}\label{lem:alt}
There are \(C\) and \(a_2>0\) such that for \(1\le s'\le s\le R/2\) and \(q\ge2\) the following event \(\Alt_q\) has probability at most \((C(s'/s)^{a_2})^{q-2}\) under \(\mu^+_{\Lambda_R}\): there are circuits \(\gamma_1,\dots,\gamma_q\) of \(\omega\) round \(0\), each \(\gamma_{i+1}\) inside \(\gamma_i\), with \(P(\gamma_{i+1})=-P(\gamma_i)\), such that the insides \(I_i\) of \(\gamma_i\) satisfy \(d(I_1)\le s'\) and \(I_q\not\subset\Lambda_s\).
\end{lemma}

\begin{proof}
Let \(H_0=\Lambda_R\) and \(e_0=+\). As long as it exists, let \(H_{a+1}\) be the domain bounded by the outermost circuit of \(\omega^{-e_a}\) round \(0\) in \(H_a\), and \(e_{a+1}=-e_a\). Given \(H_a\) and the even data on and outside \(\partial H_a\), the law in \(H_a\) is \(\mu_{H_a}^{e_a}\).

(i) Assume \(\Alt_q\), and let \(a\) be maximal with \(I_1\subset H_a\). Then \(P(\gamma_1)=e_a\), since otherwise \(I_1\subset H_{a+1}\). So \(P(\gamma_2)=-e_a\) and \(I_2\subset H_{a+1}\), and by induction \(I_i\subset H_{a+i-1}\) for \(2\le i\le q\). The circuits \(\gamma_1\) and \(\partial H_{a+1}\) have different signs, so they are disjoint and nested, and since \(I_1\not\subset H_{a+1}\) we have \(H_{a+1}\subset I_1\) and \(d(H_{a+1})\le s'\). Let \(b\) be the first index with \(d(H_b)\le s'\). Then \(b\le a+1\), and none of \(H_b,\dots,H_{b+q-2}\) is contained in \(\Lambda_s\), because they contain \(I_q\).

(ii) Let \(H=H_a\) satisfy \(d(H)\le s'\), with \(e_a=+\), say. Assume that the union of \(\omega^+\) in \(H\) and the complement of \(H\) contains a circuit \(\Gamma\) in \(\Lambda_s\) round \(\Lambda_{2s'}\). A circuit \(\gamma\) of \(\omega^-\) round \(0\) in \(H\) does not meet \(\Gamma\). It does not surround \(\Gamma\) either, because the inside of \(\gamma\) lies in \(H\), and \(\Gamma\) surrounds a point that is not in \(H\). So \(\gamma\) lies inside \(\Gamma\), and \(H_{a+1}\subset\Lambda_s\) if it exists. By Lemma~\ref{lem:FKG}(b) the law \(\mu_H^+\) dominates the law in \(H\) under \(\mu^-_{\Lambda_{2R}}\) given any data on and outside \(\partial H\). So the conditional probability that \(\Gamma\) exists is at least the probability under \(\mu^-_{\Lambda_{2R}}\) that \(\omega^+\) has a circuit in one of the annuli \(\Lambda_{2^{k+1}s'}\setminus\Lambda_{2^ks'}\) with \(k\ge1\) and \(2^{k+1}s'\le s\). By Lemma~\ref{lem:circ}(c), applied successively, this is at least \(1-C(s'/s)^{a_2}\), where \(C\) takes care of the bounded scales.

By (ii) each of the \(q-2\) steps from \(H_b\) to \(H_{b+q-2}\) costs a factor \(C(s'/s)^{a_2}\).
\end{proof}

\begin{proposition}\label{prop:onearm}
For every \(e>0\) there is \(C_e\) such that for \(\lambda\ge2\), \(r\ge r_0(e,\lambda)\), \(R=\lambda r\) and \(r\le s\le R/2\)
\begin{equation*}
 \mu^+_{\Lambda_R}[\mathrm A(r,s)]\le C_e(\log\lambda+2)^{C_e}\Bigl(\frac rs\Bigr)^{\xP-e}.
\end{equation*}
\end{proposition}

\begin{proof}
Let \(e<\xP\), \(\kappa=e/\xP\) and \(s'=s(r/s)^\kappa\in[r,s]\). Put \(V_0=\Lambda_R\) and \(V_{j+1}=V_j'\), as long as \(d_j=d(V_j)>r\), and let \(d_j=0\) after the sequence has stopped. By Lemma~\ref{lem:hole}, also with the lattices exchanged, the law in \(V_j\) given \(V_0,\dots,V_j\) and the data outside \(V_j\) is flat. So Lemma~\ref{lem:step} applies in every step. The domains \(V_j\) are alternately even and odd. We abbreviate \(L=\log\lambda+2\).

(i) We have \(r\le\CR(0,V_j)\le4R\), and in each step \(\CR(0,V_j)\) is halved or the sequence stops with probability at least \(C^{-1}\). So the expected number of \(j\) with \(d_j>r\) is at most \(CL\).

(ii) Let \(J\ge1\) be the first index with \(d_J\le s'\). For \(r\le\rho\le s'\), Lemma~\ref{lem:step} and (i) give
\begin{equation*}
 \mu[d_J\le\rho]\le\sum_{j\ge1}\EE\Bigl[C\Bigl(\frac\rho{d_{j-1}}\Bigr)^{\xP};\,d_{j-1}>s'\Bigr]\le CL\Bigl(\frac\rho{s'}\Bigr)^{\xP}.
\end{equation*}
If \(\mu[d_{J+i}\le\rho]\le b_i(\rho/s')^{\xP}\) for all these \(\rho\), then we sum over the dyadic scale of \(d_{J+i}/\rho\), use Lemma~\ref{lem:step}, and obtain the same for \(i+1\) with \(b_{i+1}=CLb_i\). So \(b_i\le(CL)^{i+1}\).

(iii) Fix an integer \(i_0\). With probability at least \(1-(CL)^{i_0+1}(r/s')^{\xP}\) we have \(d_{J+i_0}>r\). Then \(V_J,\dots,V_{J+i_0}\) contain \(\Lambda_r\) in their interior, and at least \(k=\lfloor i_0/2\rfloor\) of them are even. An even \(V_j\), \(j\ge1\), is bounded by a circuit of \(\omega\). On \(\mathrm A(r,s)\) it is therefore not contained in \(\Lambda_s\). Let \(\Geo_k\) be the event that at least \(k\) of the domains \(V_j\), \(j\ge J\), are even, satisfy \(d(V_j)\le s'\) and are not contained in \(\Lambda_s\).

(iv) The flat law in \(V_j\) is symmetric under the reflection of the height at \(h(\partial V_j)\). This reflection preserves the boundary cluster and changes the sign of \(h(\partial V_{j+1})-h(\partial V_j)=\pm1\). So given all domains \(V_j\), these increments are independent fair signs, and \(P\) changes its sign between two consecutive even domains with probability \(\frac12\), independently. Hence on \(\Geo_k\) there are with conditional probability at least \(\frac12\) at least \(\frac{k-1}2\) changes among the first \(k\) of these domains. Then \(\Alt_q\) holds with \(q=\lceil\frac{k+1}2\rceil\). Lemma~\ref{lem:alt} gives
\begin{equation*}
 \mu[\Geo_k]\le2\mu[\Alt_q]\le2\Bigl(C\Bigl(\frac{s'}s\Bigr)^{a_2}\Bigr)^{q-2}=2\Bigl(C\Bigl(\frac rs\Bigr)^{\kappa a_2}\Bigr)^{q-2}.
\end{equation*}
We choose \(i_0\) so large that \(\kappa a_2(q-2)\ge\xP\). By (iii) \(\mu[\mathrm A(r,s)]\) is then at most \((CL)^{i_0+1}(r/s)^{(1-\kappa)\xP}+C_e(r/s)^{\xP}\), and \((1-\kappa)\xP=\xP-e\).
\end{proof}

\section{Two crossing components}\label{sec:two}

Let \(1<c\le2\), \(r_1>0\) and \(M>1\), \(\bar b=\Lambda_{Mr_1}\), and let \(\mathcal N\) be the number of components of \(\bar b\setminus\omega\) that meet both \(\Lambda_{r_1}\) and \(\partial\bar b\). We call them \emph{crossing components}. In terms of odd faces, a component is a set of odd faces that are joined through closed edges of \(\Le\), and it meets \(\partial\bar b\) if it contains an odd face at a closed edge of \(\partial\bar b\). If \(\mathcal N\ge1\), then \(\mathrm A(r_1,Mr_1)\) occurs. The event \(\{\mathcal N\ge2\}\) is not a polychromatic arm event, because two crossing components can be separated by two arms of \(\omega\) with the same sign.

\begin{lemma}\label{lem:two}
There are \(C\) and \(\delta\in(0,1)\) such that for \(M\ge C\), \(r_1\ge C\) and every even domain \(D\supset\Lambda_{2Mr_1}\)
\begin{equation*}
 \mu_D^+[\mathcal N\ge2]\le CM^{-\delta}\mu_D^+[\mathcal N\ge1].
\end{equation*}
\end{lemma}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.92,line join=round,line cap=round]
\fill[black!3] (0,0) rectangle (11,4.4);
\path[fill=black!17] (0.9,0) .. controls (1.5,1.2) and (0.7,2.6) .. (1.25,4.4) -- (2.35,4.4) .. controls (1.9,3.0) and (2.7,1.6) .. (2.25,0) -- cycle;
\path[fill=black!17] (6.9,0) .. controls (6.4,1.4) and (7.4,2.8) .. (6.8,4.4) -- (7.8,4.4) .. controls (8.3,3.0) and (7.5,1.4) .. (8.1,0) -- cycle;
\path[fill=black!17] (4.75,0) .. controls (4.6,0.8) and (5.0,1.5) .. (5.2,1.75) .. controls (5.6,1.5) and (5.6,0.7) .. (5.6,0) -- cycle;
\draw[pluscol,line width=1.5pt] (2.25,0) .. controls (2.7,1.6) and (1.9,3.0) .. (2.35,4.4);
\draw[pluscol,line width=1.5pt] (6.9,0) .. controls (6.4,1.4) and (7.4,2.8) .. (6.8,4.4);
\draw[pluscol,line width=1.5pt] (4.75,0) .. controls (4.6,0.8) and (5.0,1.5) .. (5.2,1.75) .. controls (5.6,1.5) and (5.6,0.7) .. (5.6,0);
\draw[black!55,line width=0.8pt] (0,0) -- (11,0) (0,4.4) -- (11,4.4);
\draw[minuscol,line width=1.2pt,densely dashed] (2.27,2.95) -- (6.97,2.95);
\node[minuscol] at (4.5,3.2) {\small arc \(a_t\)};
\node at (1.75,2.2) {\small\(X_1\)};
\node at (7.45,2.2) {\small\(X_2\)};
\node at (4.35,2.2) {\small strand \(W\)};
\node at (5.17,0.6) {\small\(X'\)};
\node[pluscol,right] at (8.35,1.5) {\small\(\Gamma_U\), one sign};
\draw[pluscol,-{Stealth[length=4pt]},line width=0.6pt] (8.35,1.5) -- (6.95,1.85);
\node[black!70,below] at (5.5,0) {\small\(\partial\Lambda_{r_1}\)};
\node[black!70,above] at (5.5,4.4) {\small\(\partial\bar b\)};
\end{tikzpicture}
\caption{Part of the annulus between \(\partial\Lambda_{r_1}\) (bottom) and \(\partial\bar b\) (top), cut open. The crossing component \(K\) is grey. Its pieces \(X_1,X_2\) reach the outer circuit, and the piece \(X'\) does not. The pieces are joined to each other in \(\Lambda_{r_1}\). A second crossing component has to pass the strand \(W\) and each arc \(a_t\). The frontier \(\Gamma_U\) of the region \(U\) that contains the upper end of \(W\) is connected, includes the boundary of \(X'\), and consists of open edges of \(\omega\). So \(P\) has one sign on it.}
\label{fig:strand}
\end{figure}

\begin{proof}
Let \(B\) be the closed annulus between \(\partial\Lambda_{r_1}\) and \(\partial\bar b\).

\emph{Step 1: revealing one component.} Let \(K\) be a possible crossing component. The event that \(K\) is a component of \(\bar b\setminus\omega\) depends on the edges in \(\bar b\) whose dual edge has an end in \(K\). We reveal them, together with \(P\) at their ends and all even data outside \(\bar b\). An unrevealed edge can have revealed ends. Let \(\overline K\) be the closure of \(K\). A second crossing component is disjoint from \(\overline K\), and so it lies in one component \(U\) of \(\bar b\setminus\overline K\). The frontier \(\Gamma_U\) of \(U\) in \(\bar b\) consists of open edges. It is the intersection of the closed sets \(\overline U\) and \(\bar b\setminus U\), which are both connected and cover the disc \(\bar b\), and therefore \(\Gamma_U\) is connected. So \(P\) is constant on \(\Gamma_U\).

\emph{Step 2: strands.} If \(K\) contains a closed curve in \(B\) round \(\Lambda_{r_1}\), there is no second crossing component. Otherwise let \(X_1,\dots,X_n\) be the components of \(K\cap B\) whose closure meets \(\partial\bar b\). As \(K\) is connected and meets \(\Lambda_{r_1}\), the closure of each \(X_i\) meets both boundary circuits of \(B\). A \emph{strand} is a component \(W\) of \(B\setminus\bigcup_i\overline{X_i}\) that meets both boundary circuits. See Figure~\ref{fig:strand}. Since each \(\overline{X_i}\) is connected and joins the two circuits, \(W\) is simply connected, and its intersection with each of the two circuits is connected. We call these intersections the ends of \(W\). The outer end is disjoint from \(\overline K\), because the other components of \(K\cap B\) do not reach \(\partial\bar b\). So it lies in one component \(U=U_W\) of \(\bar b\setminus\overline K\). A second crossing component contains a path in \(B\) between the two circuits that is disjoint from \(\overline K\). This path runs in a strand \(W\) from end to end, and hence it lies in \(U_W\). In this case we say that \(W\) is crossed.

\emph{Step 3: blocking.} Let \(W\) be a strand, \(U=U_W\), and let \(+\) be the sign of \(P\) on \(\Gamma_U\). Let \(A_1,\dots,A_f\) be annuli in \(B\), such that each \(A_i\) is either an annulus round \(\Lambda_{r_1}\), or an annulus \(B_{2l}(z)\setminus B_l(z)\) in the interior of \(B\) for which \(B_l(z)\) contains an arc in \(W\) that separates the ends of \(W\). If the union of \(\omega^+\cap U\) and \(\bar b\setminus U\) contains a circuit in \(A_i\) round its hole, then \(W\) is not crossed. Indeed, a crossing path in \(U\setminus\omega\) would meet this circuit, in a point of \(U\) and hence of \(\omega^+\). We claim that
\begin{equation}\label{eq:block}
 \mu_D^+[W\text{ is crossed}\mid\text{revealed data}]\le\mu^-_{\bar b}[\omega^+\text{ has no circuit round the hole in any }A_i].
\end{equation}
We can also reveal all data outside \(U\) and on \(\partial\bar b\). We apply Lemma~\ref{lem:FKG}(b) to the unrevealed part in \(U\). Its law does not increase if we change all revealed vertices outside \(\Gamma_U\) to \(-\), open all edges between them and close the edges between them and \(\Gamma_U\). After this change the revealed ends of the edges in \(U\) are the vertices of \(\Gamma_U\), with the sign \(+\) and in one cluster, and vertices of \(\partial\bar b\) in \(U\) with the sign \(-\). The latter are joined to each other outside \(\bar b\) or along \(\partial\bar b\cap U\). By \eqref{eq:cut} we can now change all vertices of \(\bar b\setminus U\) to \(+\) and open the edges between them without a change of the law in \(U\). The resulting data are larger than all data outside \(U\) that are possible under \(\mu^-_{\bar b}\). This proves \eqref{eq:block}, because the existence of a circuit in the union above is an increasing event of the data in \(U\).

\emph{Step 4: many annuli in thin strands.} Let \(Q=\lfloor\log_2M\rfloor-2\) and \(S_q=\{2^qr_1\le\abs z\le2^{q+1}r_1\}\) for \(1\le q\le Q\). Let \(W\) be a strand that can be crossed by a path of odd faces, and \(t\) not an integer. As \(W\) is simply connected, exactly one of the arcs of \(W\cap\{\abs z=t\}\) that bound the component of \(W\cap\{\abs z<t\}\) at the inner end separates the two ends of \(W\). We call it \(a_t\) and its length \(\ell(t)\). A crossing path of edges of \(\Lo\) passes from one side of \(a_t\) to the other through a unit square \([i,i+1]\times[j,j+1]\) whose interior lies in \(W\). In the four squares on the diagonals the edges of \(\Lo\) meet the level \(t\) twice or not at all. So we can take a square that is not on a diagonal, and there the level set has length \(1\). Hence \(\ell(t)\ge1\). Let \(\alpha_W(q)\) be the mean of \(\ell(t)/(2^qr_1)\) over \(2^qr_1\le t\le2^{q+1}r_1\). As the strands are disjoint, \(\sum_W\alpha_W(q)\le16\).

Let \(\alpha=\alpha_W(q)\le\frac1{64}\) and \(l=4\alpha2^qr_1\ge4\). By Markov's inequality the numbers \(t\) in the middle half of \([2^qr_1,2^{q+1}r_1]\) with \(\ell(t)\le l\) have measure at least \(2^qr_1/4\). So we can choose at least \(1/(128\alpha)\) of them with mutual distances greater than \(4l\). For each of them \(a_t\) lies in a ball \(B_l(z_t)\) with \(z_t\in a_t\), and the balls \(B_{2l}(z_t)\) are disjoint and contained in \(S_q\). If \(\alpha>\frac1{64}\) we take one annulus round \(\Lambda_{r_1}\) in \(S_q\). By Lemma~\ref{lem:circ}, applied successively, the right side of \eqref{eq:block} for all these annuli is at most \(\exp(-a_3\sum_q1/\alpha_W(q))\) with some \(a_3>0\).

\emph{Step 5: the sum over the strands.} Let \(\bar\alpha_W=Q^{-1}\sum_q\alpha_W(q)\). Then \(\sum_q1/\alpha_W(q)\ge Q/\bar\alpha_W\) and \(\sum_W\bar\alpha_W\le16\). For \(a_3Q\ge16\) the function \(x^{-1}\exp(-a_3Q/x)\) increases on \((0,16]\). So, given that \(K\) is a crossing component, there is a second one with probability at most
\begin{equation*}
 \sum_W\ee^{-a_3Q/\bar\alpha_W}\le\sum_W\frac{\bar\alpha_W}{16}\,\ee^{-a_3Q/16}\le\ee^{-a_3Q/16}\le CM^{-\delta}.
\end{equation*}
We sum over \(K\) and obtain \(\mu_D^+[\mathcal N;\mathcal N\ge2]\le CM^{-\delta}\mu_D^+[\mathcal N]\). If \(CM^{-\delta}\le\frac12\), this gives \(\mu_D^+[\mathcal N]\le2\mu_D^+[\mathcal N\ge1]\), and hence \(\mu_D^+[\mathcal N\ge2]\le2CM^{-\delta}\mu_D^+[\mathcal N\ge1]\).
\end{proof}

\section{The lower bound}\label{sec:lower}

\begin{theorem}\label{thm:Pi}
Let \(\sqrt2\le c\le2\). For every \(\varepsilon>0\) there are \(C_\varepsilon\) and \(\lambda_0(\varepsilon)\) such that for \(R/r\ge\lambda_0(\varepsilon)\) and \(r\ge r_0(\varepsilon,R/r)\)
\begin{equation*}
 \Pi(r,R)\ge C_\varepsilon^{-1}\Bigl(\frac rR\Bigr)^{\xP+\varepsilon}.
\end{equation*}
\end{theorem}

\begin{proof}
Let \(D=\Lambda_R\), and let \(\delta\) be the constant of Lemma~\ref{lem:two}. We take a small \(e\in(0,\frac\delta8]\) and put \(\lambda=R/r_1\), \(M=\lambda^{4e/\delta}\le\lambda^{1/2}\), \(\rho=Mr_1\) and \(\bar b=\Lambda_\rho\). We take \(\lambda\) large, in particular \(4\rho\le R/8\), and then \(R\ge R_0(\lambda,e)\).

(i) Let \(X\) be the average \eqref{eq:X} with \(n=R\) and with \(1/(2\lambda)\) in place of \(\varepsilon\). It is an average of \(h\) in \(\Lambda_{r_1}\). Let \(F=\cos(\pi X/2)\). As \(g(\pi/2)^2/2=\xP\), Lemma~\ref{lem:uniform} gives \(\mu_D^+[F]\ge c_0\lambda^{-\xP}\) with a constant \(c_0>0\) that does not depend on \(\lambda\) and \(e\). Write \(X=h(0)+Y\) with \(Y=\sum_zw_z(h(z)-h(0))\). As \(h(0)\) is even, \(F=P(0)\cos(\pi Y/2)\). By \eqref{eq:Ps} the differences of \(h\) are functions of the products \(P(x)s(u)\) in \(\Lambda_{r_1}\), and \(Y\) changes its sign under \(P\to-P\). So \(F\) is a function of \((P,s)\) in \(\Lambda_{r_1}\) with \(\abs F\le1\), and it is odd under \(P\to-P\) for fixed \(s\).

(ii) Let \(\mathcal N\) be as in Section~\ref{sec:two}. Given the even data, \(s\) is constant on the components of \(D\setminus\omega\), with independent fair signs (Lemma~\ref{lem:free}(a)). If \(\mathcal N\le1\), then two odd faces of \(\Lambda_{r_1}\) are in the same component of \(D\setminus\omega\) if and only if they are in the same component of \(\bar b\setminus\omega\). Otherwise their components in \(\bar b\setminus\omega\) would be different and both meet \(\partial\bar b\). So the conditional expectation of \(F\,\one\{\mathcal N\le1\}\) given the even data is a function of the even data in \(\bar b\), bounded by \(1\) and odd under \(P\to-P\). Lemma~\ref{lem:flip}(b) with \(B=\emptyset\) gives
\begin{equation*}
 \bigl|\mu_D^+[F;\mathcal N\le1]\bigr|\le\Pi_D(\bar b)=\Pi(\rho,R).
\end{equation*}

(iii) Let \(\gamma\) be the innermost circuit of \(\omega\) that surrounds \(\bar b\) or is equal to \(\partial\bar b\). It exists, because \(\partial D\subset\omega\). Given \(\gamma\subset\omega\), the odd data and the even data inside, with \(P\) multiplied by \(P(\gamma)\), are independent of the outside and of \(P(\gamma)\). The event \(\{\mathcal N\ge2\}\) does not change under \(P\to-P\), and \(F\) is odd. So, with \(q(\gamma)\ge0\) from \eqref{eq:q},
\begin{align*}
 \bigl|\mu_D^+[F;\mathcal N\ge2]\bigr|&=\Bigl|\sum_\gamma\mu_D^+[\gamma\subset\omega]\,q(\gamma)\,\mu^+_{D_\gamma}[F;\mathcal N\ge2,\gamma\text{ innermost}]\Bigr|\\
 &\le\sum_\gamma q(\gamma)\,\mu_D^+[\mathcal N\ge2,\gamma\text{ innermost}].
\end{align*}
If \(\gamma=\partial\bar b\), then \(\mathcal N=0\) and the term is zero. For the other \(\gamma\) let \(i\ge0\) be the integer with \(\gamma\subset\Lambda_{2^{i+1}\rho}\) and \(\gamma\not\subset\Lambda_{2^i\rho}\), and \(\sigma=2^{i+1}\rho\). Then \(2^i\rho\le R\). We bound the two factors.

\emph{The factor \(q(\gamma)\).} If \(4\sigma<R/8\), then Lemma~\ref{lem:sheetFKG}, Lemma~\ref{lem:decouple}(b),(c) and \eqref{eq:arm} give
\begin{align*}
 q(\gamma)&\le\QQ_D\bigl[\Lambda_{2\sigma}\joined{}\partial D\text{ in }\nu\text{ and in }\nu'\bigm|\nu=\nu'=1\text{ on }E(\Lambda_\sigma)\bigr]\\
 &\le C\,\Pi_D(\Lambda_{2\sigma})\le C\mu_D^+[\cC\text{ meets }\Lambda_{4\sigma}]\le C\Bigl(\frac{2^i\rho}R\Bigr)^{\xP}.
\end{align*}
For the other \(i\) the last bound is trivial.

\emph{The probability.} If \(i\ge3\), then \(\mathrm A(4\rho,2^{i-1}\rho)\) occurs, and this event depends on the even data outside \(\Lambda_{3\rho}\). The event \(\{\mathcal N\ge2\}\) depends on the even data in \(\Lambda_\rho\). By Lemma~\ref{lem:decouple}(a), Lemma~\ref{lem:two} and Proposition~\ref{prop:onearm}, used in \(\Lambda_{4\rho}\) for \(\mathrm A(r_1,\rho)\) and in \(\Lambda_R\) for \(\mathrm A(4\rho,2^{i-1}\rho)\),
\begin{align*}
 \mu_D^+\bigl[\mathcal N\ge2,\ \mathrm A(4\rho,2^{i-1}\rho)\bigr]&\le CM^{-\delta}\,\mu^+_{\Lambda_{4\rho}}[\mathrm A(r_1,\rho)]\;\mu_D^+[\mathrm A(4\rho,2^{i-1}\rho)]\\
 &\le C_e(\log\lambda+2)^{C_e}M^{-\delta-\xP+e}\,2^{-i(\xP-e)}.
\end{align*}
For \(i\le2\) the same bound holds without the event \(\mathrm A(4\rho,2^{i-1}\rho)\). We sum over the at most \(\log_2\lambda+1\) values of \(i\), use \(\rho/R=M/\lambda\) and \(2^{ie}\le\lambda^e\), and obtain
\begin{equation*}
 \bigl|\mu_D^+[F;\mathcal N\ge2]\bigr|\le C_e(\log\lambda+2)^{C_e}\lambda^{e}M^{-\delta+e}\lambda^{-\xP}.
\end{equation*}
Since \(e\le\frac\delta8\), \(M^{-\delta+e}\le M^{-3\delta/4}=\lambda^{-3e}\). So the right side is at most \(\frac{c_0}2\lambda^{-\xP}\) if \(\lambda\) is large enough, depending on \(e\).

(iv) By (i), (ii) and (iii) \(\Pi(\rho,R)\ge\frac{c_0}2\lambda^{-\xP}\). Given \(r\) and \(R\) we choose \(\lambda\) with \(R/r=\lambda^{1-4e/\delta}\) and \(r_1=R/\lambda\), so that \(\rho=r\). Then \(\Pi(r,R)\ge\frac{c_0}2(r/R)^{\xP/(1-4e/\delta)}\), and we choose \(e\) so small that the exponent is at most \(\xP+\varepsilon\).
\end{proof}

\begin{theorem}[Exponent, with Theorem~\ref{thm:exp}]\label{thm:general}
Let \(\sinh2J=\ee^{-2U}\) and \(0\le U\le J\). Then \eqref{eq:exp} holds. Moreover, for every \(\varepsilon>0\) there are \(C_\varepsilon\) and \(\lambda_0(\varepsilon)\) such that for \(R/r\ge\lambda_0(\varepsilon)\) and \(r\ge r_0(\varepsilon,R/r)\)
\begin{equation}\label{eq:L1}
 m(R)\ge C_\varepsilon^{-1}\Bigl(\frac rR\Bigr)^{\varepsilon}m(r)\,\mu^+_{\Lambda_R}\bigl[\Lambda_r\text{ is joined to }\partial\Lambda_R\text{ in }N\bigr].
\end{equation}
\end{theorem}

\begin{proof}
The upper bounds in \eqref{eq:exp} are Proposition~\ref{prop:upper}(b). For the lower bounds let \(\varepsilon>0\). By \eqref{eq:quasi} with \(r/4\) in place of \(r\) and Theorem~\ref{thm:Pi}
\begin{equation*}
 m(R)\ge C^{-1}m(r)\,\Pi(\tfrac r4,R)\ge C_\varepsilon^{-1}\Bigl(\frac rR\Bigr)^{\xP+\varepsilon}m(r)
\end{equation*}
if \(R/r\) and then \(r\) are large. With \eqref{eq:arm} this gives \eqref{eq:L1}. We fix \(\lambda\) so large that \(m(\lambda r)\ge\lambda^{-\xP-2\varepsilon}m(r)\) for all \(r\ge r_0(\varepsilon,\lambda)\), and iterate. As \(m\) does not increase, \(\liminf_{R\to\infty}\log m(R)/\log R\ge-\xP-2\varepsilon\). So \(m(R)=R^{-\xP+o(1)}\), and \eqref{eq:pair} gives the statement for the pair.
\end{proof}

\section{Numerical checks}\label{sec:checks}

We checked the finite identities by exact enumeration. On a square of \(5\times5\) vertices of the Ashkin-Teller lattice with \(+\) boundary condition, and for four values of \(c\), the six-vertex model and the Ashkin-Teller model give the same expectation of the polarization at the centre to ten digits. On a wired graph with four inner vertices the formulas with \(\omega\), with \((\tau,\tau')\) and with \((\nu,\nu')\) agree to ten digits for \(c=\sqrt2,\sqrt3,1.9,2\), and tests on small graphs found no violation of Lemmas~\ref{lem:FKG}, \ref{lem:sheetFKG} and~\ref{lem:flip}. These checks do not test the arguments about large scales.

\section*{AI assistance}
AI tools were used to find the proofs, search the literature, run the numerical checks in Section~\ref{sec:checks}, carry out separate informal checks of the arguments and of the inputs, and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}